\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=0.98in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta,positioning,calc,patterns,shapes.geometric,fit,backgrounds}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\definecolor{FinGreen}{RGB}{27,120,55}
\definecolor{FinGreenLight}{RGB}{217,240,211}
\definecolor{InfRed}{RGB}{178,24,43}
\definecolor{InfRedLight}{RGB}{253,219,199}
\definecolor{InfRedPale}{RGB}{244,165,130}
\definecolor{MixedGold}{RGB}{148,76,0}
\definecolor{MixedGoldLight}{RGB}{254,242,208}
\definecolor{OpenGray}{RGB}{115,115,115}
\definecolor{OpenGrayLight}{RGB}{235,235,235}
\definecolor{MechBlue}{RGB}{33,102,172}
\definecolor{MechBlueLight}{RGB}{224,238,248}
\definecolor{MechPurple}{RGB}{118,42,131}
\definecolor{MechPurpleLight}{RGB}{240,228,244}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\kk}{\Bbbk}
\newcommand{\BB}{\mathfrak{B}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\GG}{\mathbb{G}}
\newcommand{\DD}{\mathbb{D}}
\newcommand{\TT}{\mathcal{T}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\FK}{\mathrm{FK}}
\newcommand{\Aff}{\mathrm{Aff}}
\newcommand{\Inn}{\operatorname{Inn}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\GKdim}{\operatorname{GKdim}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\FF}{\mathbf{F}}
\newcommand{\Sn}{\mathfrak{S}}
\newcommand{\trd}{\triangleright}

\title{\bfseries Andruskiewitsch's (2023) trivial-cocycle Nichols algebra problem has a negative answer}
\author{Dave Goel}
\date{First version: December 6, 2026. This version (1.12): December 6, 2026.}

\begin{document}
\maketitle

\begin{abstract}
In the classification of pointed Hopf algebras over non-abelian groups, Andruskiewitsch's (2023) Question~25 on rack Nichols algebras with trivial constant cocycle has a negative answer. Over any field of characteristic zero, the Nichols algebra $\BB(X, \mathbf{1})$ of a finite rack $X$ with constant cocycle~$\mathbf{1}$ has finite Gelfand--Kirillov dimension if and only if $X$ is trivial, in which case it is a polynomial ring. While $\GKdim = \infty$ was known for non-root-of-unity constant cocycles $\lambda$, the case $\lambda = 1$ remained open even for the three-element dihedral quandle $\DD_3$. Quantitatively, $\dim \BB^n(X, \mathbf{1}) \ge q(n)$ (distinct-part partitions) for every finite non-quandle rack, and uniformly $\ge \exp\bigl((\frac{1}{2\log 2} - o(1))(\log n)^2\bigr)$ for every non-trivial finite indecomposable quandle. The proof is short and computer-free, using right skew derivations, a $2$D diagonal bound, and Baer--Suzuki.
\end{abstract}

\section{Introduction}\label{sec:intro}

A \emph{Nichols algebra} $\BB(V)$ of a braided vector space $(V, c)$ over a field $\kk$ is a graded algebra generated by $V$ with relations dictated by $c \in \GL(V \otimes V)$ (in characteristic~$0$, the ordinary flip yields a polynomial ring); its \emph{Gelfand--Kirillov dimension} $\GKdim \BB(V)$ measures polynomial ($\GKdim < \infty$) versus super-polynomial ($\GKdim = \infty$) growth. Under the Andruskiewitsch--Schneider lifting method~\cite{AS2002}, classifying finite-$\GKdim$ pointed Hopf algebras reduces to classifying Yetter--Drinfeld Nichols algebras. Over abelian groups (diagonal type), this classification was completed by Kharchenko~\cite{Kha1999}, Heckenberger~\cite{Hec2009}, Andruskiewitsch--Angiono--Heckenberger~\cite{AAH2019,AAH2021}, and Angiono--Garc\'ia Iglesias~\cite{AGI2025}.

\begin{figure}[p]
\centering
\vspace*{-0.22in}
\begin{tikzpicture}[>=Stealth, font=\small]

\node[anchor=west, font=\bfseries\small] at (-7.76, 7.58) {(a) Constant-cocycle landscape on $\CC^\times$ for finite indecomposable racks ($1 < |X| < \infty$)};

\begin{scope}[shift={(-4.08, 3.85)}]
  \node[font=\bfseries\small, fill=OpenGrayLight, draw=OpenGray, text=black!85, rounded corners=2.5pt, inner sep=3.5pt] at (0, 3.12) {BEFORE (prior to this paper)};

  \fill[InfRedLight!50, rounded corners=4pt] (-3.68, -2.75) rectangle (3.68, 2.75);
  \draw[InfRedPale, dashed, line width=0.8pt, rounded corners=4pt] (-3.68, -2.75) rectangle (3.68, 2.75);

  \begin{scope}[shift={(0, 0.55)}]
    \draw[black!35, thin, ->] (-3.35, 0) -- (3.35, 0) node[below left, font=\scriptsize, black!60] {$\operatorname{Re}\lambda$};
    \draw[black!35, thin, ->] (0, -1.72) -- (0, 1.98) node[below left, font=\scriptsize, black!60] {$\operatorname{Im}\lambda$};

    \draw[InfRedPale, line width=1.15pt, dashed] (0,0) circle (1.40);

    \node[align=left, font=\scriptsize, text=InfRed!85!black] at (-2.22, 1.56) {All $\lambda \notin \GG_\infty$:\\$\GKdim = \infty$~\cite{And2023,HS2020}};

    \foreach \ang in {30,45,60,90,120,135,150,210,225,240,270,300,315,330} {
      \fill[OpenGray!80] (\ang:1.40) circle (2.2pt);
    }
    \node[align=center, font=\scriptsize, text=OpenGray!90!black, fill=white, fill opacity=0.90, text opacity=1, inner sep=1.6pt, rounded corners=2pt] at (2.14, 1.44) {Other roots $\lambda \in \GG_\infty$:\\\textbf{OPEN (?)}};

    \fill[MixedGold] (-1.40, 0) circle (5.0pt);
    \draw[white, line width=0.85pt] (-1.40, 0) circle (5.0pt);

    \fill[OpenGrayLight] (1.40, 0) circle (8.2pt);
    \draw[OpenGray, line width=1.4pt, dashed] (1.40, 0) circle (8.2pt);
    \node[font=\bfseries\scriptsize, text=OpenGray!90!black] at (1.40, 0) {?};
  \end{scope}

  \node[align=left, font=\scriptsize, text=MixedGold!90!black, fill=MixedGoldLight, draw=MixedGold!80, rounded corners=2.5pt, inner sep=2.2pt] (m1b) at (-1.78, -1.78) {$\lambda = -1$ (\textbf{mixed}): finite e.g.\\on $\DD_3,\TT_4,\OO_2^4,\OO_2^5$; $\dim=\infty$\\on $\OO_2^n$ ($n\ge 6$)~\cite{AAHLRV2026}};
  \draw[MixedGold!90!black, line width=0.95pt, ->] (m1b.north) -- (-1.40, 0.34);

  \node[align=left, font=\scriptsize, text=black!80, fill=OpenGrayLight, draw=OpenGray, dashed, line width=0.85pt, rounded corners=2.5pt, inner sep=2.5pt] (p1b) at (1.84, -1.78) {$\lambda = 1$ (Q25 \textnormal{\cite{And2023}}):\\\textbf{OPEN (?)}\\Unknown even for $\DD_3$};
  \draw[OpenGray, line width=1.0pt, ->] (p1b.north) -- (1.40, 0.22);
\end{scope}

\draw[line width=2.4pt, InfRed, ->] (-0.28, 3.85) -- (0.28, 3.85);

\begin{scope}[shift={(4.08, 3.85)}]
  \node[font=\bfseries\small, fill=InfRedLight, draw=InfRed, text=InfRed!90!black, rounded corners=2.5pt, inner sep=3.5pt] at (0, 3.12) {AFTER (this paper)};

  \fill[InfRedLight!50, rounded corners=4pt] (-3.68, -2.75) rectangle (3.68, 2.75);
  \draw[InfRedPale, dashed, line width=0.8pt, rounded corners=4pt] (-3.68, -2.75) rectangle (3.68, 2.75);

  \begin{scope}[shift={(0, 0.55)}]
    \draw[black!35, thin, ->] (-3.35, 0) -- (3.35, 0) node[below left, font=\scriptsize, black!60] {$\operatorname{Re}\lambda$};
    \draw[black!35, thin, ->] (0, -1.72) -- (0, 1.98) node[below left, font=\scriptsize, black!60] {$\operatorname{Im}\lambda$};

    \draw[InfRedPale, line width=1.15pt, dashed] (0,0) circle (1.40);

    \node[align=left, font=\scriptsize, text=InfRed!85!black] at (-2.22, 1.56) {All $\lambda \notin \GG_\infty$:\\$\GKdim = \infty$~\cite{And2023,HS2020}};

    \foreach \ang in {30,45,60,90,120,135,150,210,225,240,270,300,315,330} {
      \fill[OpenGray!80] (\ang:1.40) circle (2.2pt);
    }
    \node[align=center, font=\scriptsize, text=OpenGray!90!black, fill=white, fill opacity=0.90, text opacity=1, inner sep=1.6pt, rounded corners=2pt] at (2.14, 1.44) {Other roots $\lambda \in \GG_\infty$:\\\textbf{still OPEN (?)}};

    \fill[MixedGold] (-1.40, 0) circle (5.0pt);
    \draw[white, line width=0.85pt] (-1.40, 0) circle (5.0pt);

    \fill[InfRed!22] (1.40, 0) circle (14pt);
    \fill[InfRed] (1.40, 0) circle (7.6pt);
    \draw[white, line width=1.1pt] (1.40, 0) circle (7.6pt);
    \node[font=\bfseries\scriptsize, text=white] at (1.40, 0) {$\infty$};
  \end{scope}

  \node[align=left, font=\scriptsize, text=MixedGold!90!black, fill=MixedGoldLight, draw=MixedGold!80, rounded corners=2.5pt, inner sep=2.2pt] (m1a) at (-1.78, -1.78) {$\lambda = -1$ (\textbf{unchanged}):\\finite e.g.\ on $\DD_3,\TT_4,\OO_2^4,\OO_2^5$;\\$\dim=\infty$ on $\OO_2^n$ ($n\ge 6$)~\cite{AAHLRV2026}};
  \draw[MixedGold!90!black, line width=0.95pt, ->] (m1a.north) -- (-1.40, 0.34);

  \node[align=left, font=\scriptsize, text=white, fill=InfRed, draw=InfRed!65!black, line width=1.1pt, rounded corners=2.5pt, inner sep=2.2pt] (p1a) at (1.84, -1.78) {\textbf{$\lambda = 1$ (Q25 CLOSED):}\\\textbf{$\GKdim \BB(X,\mathbf{1}) = \infty$}\\for EVERY $1 < |X| < \infty$};
  \draw[InfRed, line width=1.35pt, ->] (p1a.north) -- (1.40, 0.22);
\end{scope}

\draw[black!25, line width=0.7pt] (-7.76, 0.65) -- (7.76, 0.65);

\node[anchor=west, font=\bfseries\small] at (-7.76, 0.22) {(b) Finite-rack dichotomy at $\lambda = 1$ (Theorem~\ref*{thm:dichotomy}: complete dichotomy)};

\begin{scope}[shift={(-4.08, -3.20)}]
  \node[font=\bfseries\small, fill=OpenGrayLight, draw=OpenGray, text=black!85, rounded corners=2.5pt, inner sep=3.5pt] at (0, 2.86) {BEFORE (at $\lambda = 1$)};

  \draw[black!55, line width=0.9pt, rounded corners=4pt] (-3.68, -2.45) rectangle (3.68, 2.45);

  \fill[FinGreenLight, rounded corners=3pt] (-3.56, -2.33) rectangle (-1.52, 2.33);
  \draw[FinGreen, line width=0.95pt, rounded corners=3pt] (-3.56, -2.33) rectangle (-1.52, 2.33);
  \node[align=center, font=\scriptsize, text=FinGreen!85!black] at (-2.54, 0.0) {\textbf{Trivial racks}\\[2pt]$x \trd y = y$\\[5pt]$\BB \cong \kk[x_i]$\\[4pt]$\GKdim = |X|$\\(finite)};

  \fill[OpenGrayLight, rounded corners=2.5pt] (-1.38, 0.88) rectangle (3.56, 2.33);
  \draw[OpenGray, dashed, line width=0.85pt, rounded corners=2.5pt] (-1.38, 0.88) rectangle (3.56, 2.33);
  \node[align=center, font=\fontsize{6.6}{8.2}\selectfont, text=black!75] at (1.09, 1.60) {\textbf{Non-quandle racks} ($x \trd x \neq x$)\\[2pt]\textbf{OPEN (?)} --- no rack criterion};

  \fill[OpenGrayLight, rounded corners=2.5pt] (-1.38, -0.72) rectangle (3.56, 0.72);
  \draw[OpenGray, dashed, line width=0.85pt, rounded corners=2.5pt] (-1.38, -0.72) rectangle (3.56, 0.72);
  \node[align=center, font=\fontsize{6.6}{8.2}\selectfont, text=black!75] at (1.09, 0.00) {\textbf{Indecomposable quandles} ($|X|\ge 3$)\\[2pt]\textbf{OPEN (?)} (Q25) --- e.g.\ $\DD_3, \TT_4$};

  \fill[OpenGrayLight, rounded corners=2.5pt] (-1.38, -2.33) rectangle (3.56, -0.88);
  \draw[OpenGray, dashed, line width=0.85pt, rounded corners=2.5pt] (-1.38, -2.33) rectangle (3.56, -0.88);
  \node[align=center, font=\fontsize{6.6}{8.2}\selectfont, text=black!75] at (1.09, -1.60) {\textbf{Decomposable non-trivial quandles}\\[2pt]\textbf{OPEN (?)} --- polynomial $\GKdim$?};
\end{scope}

\draw[line width=2.4pt, InfRed, ->] (-0.28, -3.20) -- (0.28, -3.20);

\begin{scope}[shift={(4.08, -3.20)}]
  \node[font=\bfseries\small, fill=InfRedLight, draw=InfRed, text=InfRed!90!black, rounded corners=2.5pt, inner sep=3.5pt] at (0, 2.86) {AFTER (Theorem~\ref*{thm:dichotomy} dichotomy)};

  \draw[black!55, line width=0.9pt, rounded corners=4pt] (-3.68, -2.45) rectangle (3.68, 2.45);

  \fill[FinGreenLight, rounded corners=3pt] (-3.56, -2.33) rectangle (-1.52, 2.33);
  \draw[FinGreen, line width=0.95pt, rounded corners=3pt] (-3.56, -2.33) rectangle (-1.52, 2.33);
  \node[align=center, font=\scriptsize, text=FinGreen!85!black] at (-2.54, 0.0) {\textbf{Trivial racks}\\[2pt]$x \trd y = y$\\[5pt]$\BB \cong \kk[x_i]$\\[4pt]$\GKdim = |X|$\\(ONLY finite)};

  \draw[black, line width=1.7pt] (-1.45, -2.38) -- (-1.45, 2.38);

  \fill[InfRed!90, rounded corners=2.5pt] (-1.36, 0.88) rectangle (3.56, 2.33);
  \draw[InfRed!60!black, line width=1pt, rounded corners=2.5pt] (-1.36, 0.88) rectangle (3.56, 2.33);
  \node[align=center, font=\fontsize{6.3}{7.8}\selectfont, text=white] at (1.10, 1.60) {\textbf{Non-quandles: $\GKdim = \infty$}\\[1pt]$\dim\BB^n \ge q(n) = \exp\bigl((\tfrac{\pi}{\sqrt{3}}-o(1))\sqrt{n}\bigr)$\\[1pt]($C_d$ to $2$D diagonal, Cor.~\ref*{cor:nonquandle})};

  \fill[InfRed!90, rounded corners=2.5pt] (-1.36, -0.72) rectangle (3.56, 0.72);
  \draw[InfRed!60!black, line width=1pt, rounded corners=2.5pt] (-1.36, -0.72) rectangle (3.56, 0.72);
  \node[align=center, font=\fontsize{6.3}{7.8}\selectfont, text=white] at (1.10, 0.00) {\textbf{Indecomposable quandles (Q25)}\\[1pt]\textbf{$\GKdim = \infty$} (non-diagonal, Thm.~\ref*{thm:quandle})\\[1pt]$\dim\BB^n \ge \exp\bigl((\tfrac{1}{2\log 2}-o(1))(\log n)^2\bigr)$};

  \fill[InfRed!90, rounded corners=2.5pt] (-1.36, -2.33) rectangle (3.56, -0.88);
  \draw[InfRed!60!black, line width=1pt, rounded corners=2.5pt] (-1.36, -2.33) rectangle (3.56, -0.88);
  \node[align=center, font=\fontsize{6.3}{7.8}\selectfont, text=white] at (1.10, -1.60) {\textbf{Decomposable non-trivial quandles}\\[1pt]\textbf{$\GKdim = \infty$} (Thm.~\ref*{thm:dichotomy})\\[1pt]$\dim\BB^n \ge q(n)$ or quandle bound};
\end{scope}

\begin{scope}[shift={(0, -6.28)}]
  \fill[FinGreenLight] (-7.55, -0.14) rectangle (-7.18, 0.14);
  \draw[FinGreen, line width=0.8pt] (-7.55, -0.14) rectangle (-7.18, 0.14);
  \node[anchor=west, font=\fontsize{6.6}{8}\selectfont] at (-7.10, 0) {Finite $\GKdim$ (prior)};

  \fill[MixedGoldLight] (-4.05, -0.14) rectangle (-3.68, 0.14);
  \draw[MixedGold, line width=0.9pt, double] (-4.05, -0.14) rectangle (-3.68, 0.14);
  \fill[MixedGold] (-3.865, 0) circle (2.2pt);
  \node[anchor=west, font=\fontsize{6.6}{8}\selectfont] at (-3.60, 0) {Mixed ($\lambda=-1$)};

  \fill[InfRedLight!75] (-1.30, -0.14) rectangle (-0.93, 0.14);
  \draw[InfRedPale, dashed, line width=0.8pt] (-1.30, -0.14) rectangle (-0.93, 0.14);
  \node[anchor=west, font=\fontsize{6.6}{8}\selectfont] at (-0.85, 0) {$\GKdim=\infty$ (prior)};

  \fill[InfRed] (1.85, -0.14) rectangle (2.22, 0.14);
  \draw[InfRed!60!black, line width=0.8pt] (1.85, -0.14) rectangle (2.22, 0.14);
  \node[anchor=west, font=\fontsize{6.6}{8}\selectfont] at (2.30, 0) {\textbf{$\GKdim=\infty$ (NEW)}};

  \fill[white] (5.55, -0.14) rectangle (5.92, 0.14);
  \draw[OpenGray, dashed, line width=0.95pt] (5.55, -0.14) rectangle (5.92, 0.14);
  \node[font=\bfseries\fontsize{6.0}{6.0}\selectfont, text=black!80] at (5.735, 0) {?};
  \node[anchor=west, font=\fontsize{6.6}{8}\selectfont] at (6.00, 0) {Open (?)};
\end{scope}

\end{tikzpicture}
\caption{Before-and-after summary of the main results over characteristic~$0$. \textbf{(a)}~On the complex $\lambda$-plane of constant $2$-cocycles for finite indecomposable racks ($1 < |X| < \infty$), $\GKdim \BB(X, \lambda) = \infty$ was recorded off the roots of unity $\GG_\infty$~\cite{And2023,HS2020}, while $\lambda = -1$ is mixed (exhibiting finite-dimensional examples such as $\DD_3, \TT_4, \OO_2^4, \OO_2^5$ alongside infinite-dimensional transposition racks $\OO_2^n$ for $n \ge 6$~\cite{AAHLRV2026}, with general $\GKdim$ open). Corollary~\ref{cor:q25} settles $\lambda = 1$ (Andruskiewitsch's Question~25~\cite{And2023}) completely in the negative ($\GKdim = \infty$ for all $1 < |X| < \infty$); other roots of unity $\lambda \in \GG_\infty \setminus \{\pm 1\}$ remain open. \textbf{(b)}~At $\lambda = 1$ across \emph{all} finite racks, Theorem~\ref{thm:dichotomy} closes every non-trivial stratum, where $q(n)$ counts distinct-part partitions of $n$. Non-quandles (cyclic permutation racks $C_d$) and minimal decomposable subracks reduce via elementary Fourier-plane embeddings to $2$D diagonal type (whose growth also follows from prior diagonal theory~\cite{Kha1999,AAH2019,AGI2025}), whereas finite indecomposable quandles are the non-diagonal heart of Question~25, settled uniformly by Theorem~\ref{thm:quandle}.}
\label{fig:before-after}
\end{figure}

Over non-abelian groups, where the finite-$\GKdim$ classification remains wide open, irreducible building blocks arise from braided vector spaces $(\kk X, c_q)$ of a finite indecomposable \emph{rack} $(X, \trd)$ (a set with a self-distributive conjugation-like operation) and a scalar $2$-cocycle \mbox{$q \colon X \times X \to \kk^\times$}~\cite{AG2003}. For constant cocycles $q \equiv \lambda \in \kk^\times$, writing $\BB(X, \lambda) := \BB(\kk X, c_\lambda)$ with $c_\lambda(x \otimes y) = \lambda (x \trd y) \otimes x$ and $\GG_\infty \subset \kk^\times$ for the roots of unity, $\GKdim \BB(X, \lambda) = \infty$ whenever $\operatorname{char}\kk = 0$, $1 < |X| < \infty$, and $\lambda \notin \GG_\infty$~\cite[\S 3.5, p.~22]{And2023} (via~\cite[Ex.~1.10.10]{HS2020}). At $\lambda = -1$, small \emph{quandles} (racks with $x \trd x = x$) yield finite-dimensional algebras---the Fomin--Kirillov algebra $\BB(\DD_3, \mathbf{-1}) = \FK_3$ ($\dim = 12$~\cite{FK1999,MS2000}) of the $3$-element dihedral quandle $\DD_3$ (equilateral-triangle reflections), the tetrahedral quandle $\TT_4$ ($\dim = 72$~\cite{AG2003}), and transpositions $\OO_2^4, \OO_2^5$ in $\Sn_4, \Sn_5$---while $\dim \BB(\OO_2^n, \mathbf{-1}) = \infty$ for $n \ge 6$~\cite{AAHLRV2026}.

For roots of unity $\lambda \in \GG_\infty$, no general $\GKdim$ criterion was known; even for the canonical trivial cocycle $\lambda = 1$---pure rack-twisted swapping $c(x \otimes y) = (x \trd y) \otimes x$---the question remained open for $\DD_3$. A central open test case in the classification of pointed Hopf algebras over non-abelian groups, Question~25 of Nicol\'as Andruskiewitsch's 2023 survey~\cite[\S 3.5, pp.~21--22; \S 5, Question~25, p.~31]{And2023} (published as~\cite{And2025}) asks:
\begin{quote}\itshape
Let $X$ be an indecomposable rack with $1 < |X| < \infty$ and let $\mathbf{1} : X \times X \to \kk^\times$ be the constant cocycle~$1$; is $\GKdim \BB(X, \mathbf{1}) < \infty$?
\end{quote}

We settle Question~25 completely in the negative and prove the complete finite-rack dichotomy (Figure~\ref{fig:before-after}): at $\lambda = 1$ in characteristic~$0$, there are no non-trivial polynomial-growth racks. The moment a finite rack has a single pair $x \trd y \neq y$, its Nichols algebra jumps from a polynomial ring to $\GKdim = \infty$.

\begin{theorem}[Complete dichotomy for finite racks with constant cocycle~$\mathbf{1}$]\label{thm:dichotomy}
Let $\kk$ be any field of characteristic~$0$, and let $(X, \trd)$ be any finite rack ($1 \le |X| < \infty$). The following three conditions are equivalent:
\begin{enumerate}
\item $\GKdim \BB(X, \mathbf{1}) < \infty$;
\item $\BB(X, \mathbf{1}) \cong \kk[x : x \in X]$ is a polynomial algebra in $|X|$ commuting variables, of Gelfand--Kirillov dimension~$|X|$;
\item $X$ is a trivial rack ($x \trd y = y$ for all $x, y \in X$).
\end{enumerate}
\end{theorem}

Moreover, the proof of Theorem~\ref{thm:dichotomy} shows that every finite non-trivial rack satisfies at least one of the two explicit super-polynomial lower bounds stated in Corollary~\ref{cor:q25} below.

\begin{corollary}[Negative resolution of Andruskiewitsch's Question~25]\label{cor:q25}
For every finite indecomposable rack $X$ with $1 < |X| < \infty$ over a field $\kk$ of characteristic~$0$,
\[
\GKdim \BB(X, \mathbf{1}) = \infty.
\]
More quantitatively:
\begin{enumerate}
\item if $X$ is not a quandle, then $\dim_\kk \BB^n(X, \mathbf{1}) \ge q(n)$ for all $n \ge 0$, where $q(n) \sim \frac{1}{4\cdot 3^{1/4} n^{3/4}} e^{\pi\sqrt{n/3}}$ is the number of partitions of $n$ into distinct positive integers~\cite{HR1918,Andr1976};
\item if $X$ is a quandle, then uniformly (independent of $|X|$ and of the orders of $\varphi_x(y) = x \trd y$),
\[
\dim_\kk \BB^n(X, \mathbf{1}) \;\ge\; \exp\!\left(\left(\frac{1}{2\log 2} - o(1)\right)(\log n)^2\right) \qquad \text{as } n \to \infty.
\]
\end{enumerate}
\end{corollary}

\paragraph{Overview of the proof.}
The entire proof is self-contained, computer-free, and uses neither the classification of finite simple groups (CFSG) nor Weyl-groupoid machinery. It rests on four steps:
\begin{enumerate}
\item \emph{Exact right skew derivations (Section~\ref{sec:prelim}):} By Matsumoto's theorem~\cite{Mat1964}, the quantum symmetrizer $S_n$ satisfies $S_n(z) = \sum_{y \in X} S_{n-1}(\partial_y(z)) \otimes y$, so the right skew derivations $\partial_y$ descend to $\BB(X, \mathbf{1})$. Whenever $c \trd c = c$, repeated application of $\partial_c$ satisfies an exact $K!$-quandle-exponentiation identity (Lemma~\ref{lem:skew}(3)).
\item \emph{Two-dimensional diagonal subspace reduction (Section~\ref{sec:2d}):} For any $2$-dimensional braided vector space $(W, c_W)$ of diagonal type with matrix $q = \bigl(\begin{smallmatrix} 1 & \zeta \\ 1 & \mu \end{smallmatrix}\bigr)$ ($\zeta \neq 1$, $\mu \neq 0$), products $y_{k_1}\cdots y_{k_r}$ ($k_1 < \cdots < k_r$) of iterated braided commutators are linearly independent in $\BB(W, c_W)$, giving an elementary, machinery-free proof of $\dim_\kk \BB^n(W, c_W) \ge q(n)$ (Theorem~\ref{thm:2d}; this bound also follows from Kharchenko's PBW theorem~\cite{Kha1999} and~\cite{AAH2019,AGI2025}). Every finite non-quandle rack embeds a cyclic permutation subrack $C_d$ ($d \ge 2$), whose Fourier plane matches $\mu = \zeta$ (Corollary~\ref{cor:nonquandle}).
\item \emph{Non-$2$-Engel triple and universal self-feeding recursion for quandles (Section~\ref{sec:quandle}):} Finite indecomposable quandles $Y$ ($|Y| > 1$) are the genuinely non-diagonal heart of Question~25 (every element fixes itself, with no cyclic-shift plane to exploit). A short six-step application of the classical Baer--Suzuki theorem~\cite{Baer1957,Suz1965,Isa2008} produces a triple $a, b, c := a \trd b$ in $Y$ with $c \neq b$ and $c \trd (a \trd c) \neq a \trd c$ (Lemma~\ref{lem:baer-suzuki}). Because $c$ moves $a \trd c$, inserting $r$ versus $r+1$ copies of $b$ reaches every letter of $S := Y \setminus \{c\}$ after twisting by $\varphi_c^r \circ \varphi_a$; filtering words over $S$ by their $b$-count, $\Phi_k := \frac{1}{k!}\partial_c^k \circ \partial_a$ decodes arbitrary shorter words in $S^m$ ($m \le \lfloor (n-2)/2 \rfloor$), feeding the dimensions $g(n) := \dim_\kk \operatorname{span}_\kk\{\pi(w) : w \in S^n\}$ back into themselves via $g(n) \ge \sum_{m=0}^{\lfloor (n-2)/2 \rfloor} g(m)$ and yielding $\exp((\frac{1}{2\log 2} - o(1))(\log n)^2)$ growth (Theorem~\ref{thm:quandle}).
\item \emph{Minimal non-trivial subrack closure (Section~\ref{sec:mainproofs}):} A minimal non-trivial subrack $X_0 \subseteq X$ is either indecomposable (handled by Corollary~\ref{cor:q25}) or splits into two trivial subracks $X_0 = X_1 \sqcup X_2$ with a non-trivial action of $X_1$ on $X_2$, whose orbit-sum Fourier plane matches Theorem~\ref{thm:2d} with $\mu = 1$.
\end{enumerate}

Figure~\ref{fig:before-after} and Table~\ref{tab:comparison} summarize and contrast the main results and methods of this paper against prior work. In Section~\ref{sec:discussion}, we explain why both $\lambda = 1$ and $\operatorname{char}\kk = 0$ are sharp, note the immediate extension to infinite racks containing finite non-trivial subracks, exhibit two explicit linearly independent degree-$4$ relations in $\BB(\DD_3, \mathbf{1})$ by hand (proving non-freeness), and discuss the structural obstructions and small-degree growth data motivating the exponential growth conjecture (Conjecture~\ref{conj:exp}).

\begin{table}[htbp]
\centering
\caption{Comparison of the results and methods in this paper with prior work over characteristic~$0$.}
\label{tab:comparison}
\renewcommand{\arraystretch}{1.24}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}>{\raggedright\arraybackslash}p{0.475\textwidth}>{\raggedright\arraybackslash}p{0.495\textwidth}@{}}
\toprule
\textbf{Best result before this paper} & \textbf{New result (this paper)} \\
\midrule
No general $\GKdim$ criterion was known at any root of unity $\lambda \in \GG_\infty$; for finite indecomposable racks ($1 < |X| < \infty$), $\GKdim\BB(X,\lambda) = \infty$ was recorded for $\lambda \notin \GG_\infty$~\cite[\S 3.5]{And2023} (using~\cite[Ex.~1.10.10]{HS2020}), leaving $\lambda = 1$ open even for $\DD_3$. & \textbf{Theorem~\ref{thm:dichotomy} (Complete Dichotomy):} Over any field of characteristic~$0$ and for \emph{every} finite rack $X$, $\GKdim\BB(X,\mathbf{1}) < \infty \iff \BB(X,\mathbf{1}) \cong \kk[x : x \in X] \iff X$ is trivial. \\
\addlinespace
Question~25 of Andruskiewitsch~\cite{And2023} open for finite indecomposable racks ($1 < |X| < \infty$); prior finite-$\GKdim$ classifications settled diagonal type~\cite{AAH2019,AAH2021,AGI2025}, while $\lambda = -1$ studies focused on total dimension (\mbox{$\dim < \infty$} vs.\ \mbox{$\dim = \infty$}~\cite{FK1999,MS2000,AAHLRV2026}). & \textbf{Corollary~\ref{cor:q25} (Negative Answer to Q25):} \mbox{$\GKdim\BB(X,\mathbf{1}) = \infty$} for \emph{every} finite indecomposable rack $1 < |X| < \infty$, with explicit lower bounds $\ge q(n)$ (non-quandles) and universal bound $\exp((\frac{1}{2\log 2} - o(1))(\log n)^2)$ (quandles), proved completely computer-free. \\
\addlinespace
For $2$D diagonal type $q = \bigl(\begin{smallmatrix} 1 & \zeta \\ 1 & \mu \end{smallmatrix}\bigr)$ ($\zeta \neq 1, \mu \neq 0$), $\GKdim = \infty$ and $\dim\BB^n \ge q(n)$ already follow from Kharchenko's PBW basis~\cite{Kha1999} and~\cite{AAH2019,AGI2025}. & \textbf{Theorem~\ref{thm:2d} \& Cor.~\ref{cor:nonquandle}:} Uniform Fourier-plane reductions for all non-quandles ($C_d$) and minimal decomposable subracks ($X_1 \sqcup X_2$), paired with a short, self-contained skew-derivation proof of $\dim\BB^n(W, c_W) \ge q(n)$ requiring no PBW or Weyl-groupoid machinery. \\
\addlinespace
No growth mechanism yielding $\GKdim = \infty$ was known for constant-cocycle quandle Nichols algebras at $\lambda = 1$ (diagonal-type classifications do not apply to $\DD_3$ or $\TT_4$, and finite-dimension obstructions at $\lambda = -1$ do not yield \mbox{$\GKdim = \infty$} at $\lambda = 1$). & \textbf{Lemma~\ref{lem:baer-suzuki} \& Theorem~\ref{thm:quandle}:} Every finite indecomposable quandle ($|Y|>1$) has a non-$2$-Engel triple (via classical Baer--Suzuki~\cite{Baer1957,Suz1965,Isa2008}, zero CFSG), driving the universal self-feeding recursion $g(n) \ge \sum_{m=0}^{\lfloor (n-2)/2\rfloor} g(m)$. \\
\bottomrule
\end{tabular*}
\end{table}

\section{Preliminaries: Functoriality and Exact Right Skew Derivations}\label{sec:prelim}

Throughout this paper, $\kk$ denotes a field of characteristic~$0$ (except in Remark~\ref{rem:sharpness}, where we contrast positive characteristic and $\lambda \neq 1$). For standard background on Nichols algebras, racks, and Gelfand--Kirillov dimension, we refer to~\cite{AG2003,HS2020,KL2000}.

\begin{definition}\label{def:rack}
A \emph{rack} is a pair $(X, \trd)$ consisting of a nonempty set $X$ and a binary operation $\trd : X \times X \to X$ such that:
\begin{enumerate}
\item for every $x \in X$, the left multiplication map $\varphi_x : X \to X$, $\varphi_x(y) := x \trd y$, is a bijection;
\item for all $x, y, z \in X$, $x \trd (y \trd z) = (x \trd y) \trd (x \trd z)$ (left self-distributivity, i.e., \mbox{$\varphi_{x \trd y} = \varphi_x \varphi_y \varphi_x^{-1}$}).
\end{enumerate}
A rack $X$ is \emph{trivial} (or abelian) if $x \trd y = y$ for all $x, y \in X$; a \emph{quandle} if $x \trd x = x$ for all $x \in X$; \emph{faithful} if the map $x \mapsto \varphi_x$ is injective; and \emph{indecomposable} if its inner group $\Inn(X) := \langle \varphi_x : x \in X \rangle \le \Sym(X)$ acts transitively on $X$ (equivalently, $X$ cannot be partitioned into two nonempty $\Inn(X)$-invariant subsets~\cite[Lemma~1.15]{AG2003}). A \emph{subrack} is a nonempty subset $X_0 \subseteq X$ satisfying $x \trd X_0 = X_0$ for all $x \in X_0$, and a \emph{rack morphism} $f : X \to Y$ is a map satisfying $f(x \trd y) = f(x) \trd f(y)$ for all $x, y \in X$.
\end{definition}

Given a rack $X$, let $V := \kk X$ be the $\kk$-vector space with basis $\{x : x \in X\}$, equipped with the constant-cocycle braiding $c_V \in \GL(V \otimes V)$ given on basis elements by
\[
c_V(x \otimes y) := (x \trd y) \otimes x \qquad (x, y \in X).
\]
Self-distributivity ensures that $c_V$ satisfies the braid equation $(c_V \otimes \id_V)(\id_V \otimes c_V)(c_V \otimes \id_V) = (\id_V \otimes c_V)(c_V \otimes \id_V)(\id_V \otimes c_V)$ on $V^{\otimes 3}$. Let $T(V) = \bigoplus_{n \ge 0} T^n(V)$ be the tensor algebra, identifying each word $x_1 \cdots x_n \in X^n$ with the basis tensor $x_1 \otimes \cdots \otimes x_n \in T^n(V)$ (and the empty word with $1 \in T^0(V) = \kk$). For each $n \ge 0$, let $c_i := \id_V^{\otimes (i-1)} \otimes c_V \otimes \id_V^{\otimes (n-i-1)} \in \GL(T^n(V))$ ($1 \le i \le n - 1$). By Matsumoto's theorem~\cite{Mat1964}, each permutation $w$ in the symmetric group $\Sn_n$ has a well-defined lift $T_w := c_{i_1} \cdots c_{i_\ell} \in \GL(T^n(V))$ along any reduced expression $w = s_{i_1}\cdots s_{i_\ell}$ in adjacent transpositions $s_i = (i, i+1)$. The \emph{quantum symmetrizer} is $S_n := \sum_{w \in \Sn_n} T_w \in \End(T^n(V))$. By the shuffle factorization of $S_{m+n}$~\cite[\S 1.10]{HS2020}, the direct sum $\bigoplus_{n \ge 0} \ker(S_n)$ is a homogeneous two-sided ideal of $T(V)$, and the \emph{Nichols algebra} of $(X, \mathbf{1})$ is the $\NN_0$-graded quotient algebra
\[
\BB(X, \mathbf{1}) := \bigoplus_{n \ge 0} \BB^n(X, \mathbf{1}), \qquad \BB^n(X, \mathbf{1}) := T^n(V) / \ker(S_n),
\]
with canonical graded projection $\pi : T(V) \twoheadrightarrow \BB(X, \mathbf{1})$. The same construction defines $\BB(V, c_V)$ for any braided vector space $(V, c_V)$. When $X$ is finite, $\BB(X, \mathbf{1})$ is finitely generated in degree~$1$ by $V$, and its \emph{Gelfand--Kirillov dimension}~\cite{KL2000} is
\[
\GKdim \BB(X, \mathbf{1}) := \limsup_{N \to \infty} \frac{\log\bigl(\sum_{n=0}^N \dim_\kk \BB^n(X, \mathbf{1})\bigr)}{\log N} \in [0, \infty].
\]
(For an infinitely generated algebra $A$, $\GKdim A := \sup_B \GKdim B$, taken over all finitely generated subalgebras $B \subseteq A$~\cite{KL2000}.)

\begin{lemma}[Base change and braided functoriality]\label{lem:func}
Let $(W, c_W)$ and $(V, c_V)$ be braided vector spaces over $\kk$ (not assumed finite-dimensional).
\begin{enumerate}
\item \emph{Base change:} For any field extension $\mathbb{K}/\kk$, $\BB^n(V \otimes_\kk \mathbb{K}, c_V \otimes \id_{\mathbb{K}}) \cong \BB^n(V, c_V) \otimes_\kk \mathbb{K}$ for all $n \ge 0$; in particular, $\dim_{\mathbb{K}} \BB^n(V \otimes_\kk \mathbb{K}, c_V \otimes \id_{\mathbb{K}}) = \dim_\kk \BB^n(V, c_V)$.
\item \emph{Injective morphisms:} Any injective braided map $\iota : (W, c_W) \hookrightarrow (V, c_V)$ (meaning $(\iota \otimes \iota) \circ c_W = c_V \circ (\iota \otimes \iota)$) induces an injective graded algebra homomorphism $\BB(W, c_W) \hookrightarrow \BB(V, c_V)$, so $\dim_\kk \BB^n(V, c_V) \ge \dim_\kk \BB^n(W, c_W)$ for all $n \ge 0$. In particular, any subrack $X_0 \subseteq X$ yields $\BB(X_0, \mathbf{1}) \hookrightarrow \BB(X, \mathbf{1})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Tensoring with $\mathbb{K}$ over $\kk$ is exact, so $\ker(S_n \otimes \id_{\mathbb{K}}) = \ker(S_n) \otimes_\kk \mathbb{K}$ inside $T^n(V) \otimes_\kk \mathbb{K} \cong T^n(V \otimes_\kk \mathbb{K})$.

(2) Any injective braided map $\iota : (W, c_W) \hookrightarrow (V, c_V)$ intertwines the adjacent braidings, hence $\iota^{\otimes n} \circ T_w^W = T_w^V \circ \iota^{\otimes n}$ for all $w \in \Sn_n$ and therefore $\iota^{\otimes n} \circ S_n^W = S_n^V \circ \iota^{\otimes n}$. Since $\iota^{\otimes n}$ is injective, $\ker(S_n^W) = (\iota^{\otimes n})^{-1}(\ker S_n^V)$, yielding an injective graded algebra map $\BB(W, c_W) \hookrightarrow \BB(V, c_V)$. Every subrack inclusion $X_0 \subseteq X$ induces an injective braided linear map $\kk X_0 \hookrightarrow \kk X$.
\end{proof}

\begin{lemma}[Exact right skew derivations and the $K!$-quandle-exponentiation identity]\label{lem:skew}
Let $(X, \trd)$ be any rack and $V = \kk X$ with $c_V(x \otimes y) = (x \trd y) \otimes x$. For each $y \in X$, extend $\varphi_y(x) = y \trd x$ to a graded algebra automorphism $\varphi_y : T(V) \to T(V)$, and define a linear operator $\partial_y : T^n(V) \to T^{n-1}(V)$ ($n \ge 1$, with $\partial_y(1) := 0$) on words $x_1 \cdots x_n \in X^n$ by
\[
\partial_y(x_1 \cdots x_n) := \sum_{\substack{1 \le r \le n \\ x_r = y}} x_1 \cdots x_{r-1} \cdot \varphi_y(x_{r+1} \cdots x_n).
\]
Then:
\begin{enumerate}
\item \emph{Product rule:} $\partial_y(x) = \delta_{y, x}$ for $x \in X$, and $\partial_y(u \cdot v) = u \cdot \partial_y(v) + \partial_y(u) \cdot \varphi_y(v)$ for all $u, v \in T(V)$.
\item \emph{Descent to $\BB(X, \mathbf{1})$:} For all $n \ge 1$ and $z \in T^n(V)$,
\[
S_n(z) = \sum_{y \in X} S_{n-1}\bigl(\partial_y(z)\bigr) \otimes y \qquad (\text{a finite sum since } \partial_y(z) = 0 \text{ if } y \text{ does not occur in } z).
\]
In particular, $z \in \ker(S_n)$ if and only if $\partial_y(z) \in \ker(S_{n-1})$ for all $y \in X$, so each $\partial_y$ descends to a well-defined linear operator $\partial_y : \BB^n(X, \mathbf{1}) \to \BB^{n-1}(X, \mathbf{1})$ satisfying $\partial_y \circ \pi = \pi \circ \partial_y$.
\item \emph{Exact $K!$-quandle-exponentiation identity:} Write $\#_x(w)$ for the number of occurrences of $x \in X$ in a word $w \in X^*$. Suppose $c \in X$ satisfies $c \trd c = c$ (so $\varphi_c(c) = c$ and $\varphi_c(X \setminus \{c\}) = X \setminus \{c\}$). Let $u = z_0\, c^{b_1}\, z_1\, c^{b_2} \cdots c^{b_t}\, z_t \in X^m$ be any word where $z_0, \dots, z_t \in (X \setminus \{c\})^*$ (possibly empty) contain no occurrences of $c$ and $b_1, \dots, b_t \ge 1$, and set $K := b_1 + \cdots + b_t = \#_c(u)$ (with $t = 0$, $K = 0$ if $u = z_0$ has no $c$). Then in $T(V)$ (and hence after applying $\pi$, in $\BB(X, \mathbf{1})$):
\begin{itemize}
\item for every integer $M > K$, $\partial_c^M(u) = 0$;
\item for $M = K$,
\[
\partial_c^K(u) = K!\, z_0 \cdot \varphi_c^{b_1}(z_1) \cdot \varphi_c^{b_1 + b_2}(z_2) \cdots \varphi_c^{b_1 + \cdots + b_t}(z_t).
\]
\end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Immediate from splitting the sum over $r \in \{1, \dots, \deg u + \deg v\}$ into $r \le \deg u$ and $r > \deg u$.

(2) Every permutation $w \in \Sn_n$ factors uniquely as $w = u \cdot (s_{n-1} s_{n-2} \cdots s_r)$ with $u \in \Sn_{n-1}$ (acting on $\{1, \dots, n-1\}$) and $r = w^{-1}(n) \in \{1, \dots, n\}$ (empty product $\id$ when $r = n$), with additive Coxeter length $\ell(w) = \ell(u) + (n - r)$. By Matsumoto's theorem~\cite{Mat1964}, $T_w = (T_u \otimes \id_V) \circ c_{n-1} c_{n-2} \cdots c_r$. Applying $c_{n-1}\cdots c_r$ to $x_1 \cdots x_n$ moves $x_r$ past $x_{r+1}, \dots, x_n$ to slot~$n$ while acting on each $x_j$ ($j > r$) by $\varphi_{x_r}$, giving
\[
\sum_{r=1}^n c_{n-1}\cdots c_r(x_1 \cdots x_n) = \sum_{r=1}^n x_1 \cdots x_{r-1} \varphi_{x_r}(x_{r+1}\cdots x_n) \otimes x_r = \sum_{y \in X} \partial_y(x_1 \cdots x_n) \otimes y.
\]
Applying $S_{n-1} \otimes \id_V$ yields $S_n(z) = \sum_{y \in X} S_{n-1}(\partial_y(z)) \otimes y$. Since $\{y : y \in X\}$ is a basis of $V$, $S_n(z) = 0$ if and only if $S_{n-1}(\partial_y(z)) = 0$ for all $y \in X$, so $\partial_y(\ker S_n) \subseteq \ker S_{n-1}$.

(3) Induct on $K \ge 0$. For $K = 0$, $u = z_0 \in (X \setminus \{c\})^*$ has $\partial_c(u) = 0$, so $\partial_c^M(u) = 0$ for all $M \ge 1$ and $\partial_c^0(u) = 0!\, z_0$. For $K \ge 1$, since $\varphi_c(c) = c$ and $\varphi_c(X \setminus \{c\}) = X \setminus \{c\}$, deleting any of the $b_i$ copies of $c$ inside block $c^{b_i}$ produces the exact same word
\[
u^{(i)} := z_0 c^{b_1} z_1 \cdots z_{i-1} c^{b_i - 1} \varphi_c(z_i) c^{b_{i+1}} \varphi_c(z_{i+1}) \cdots c^{b_t} \varphi_c(z_t),
\]
which satisfies $\#_c(u^{(i)}) = K - 1$. Thus $\partial_c(u) = \sum_{i=1}^t b_i u^{(i)}$.
\begin{itemize}
\item If $M > K$, then $M - 1 > K - 1 = \#_c(u^{(i)})$, so $\partial_c^{M-1}(u^{(i)}) = 0$ for all $i$ by the inductive hypothesis, giving $\partial_c^M(u) = 0$.
\item If $M = K$, applying the inductive hypothesis to $u^{(i)}$ applies $\varphi_c^{b_1+\cdots+b_j}$ to $z_j$ for $j < i$, and applies $\varphi_c^{b_1+\cdots+b_j - 1}$ to $\varphi_c(z_j)$ for $j \ge i$ (if $b_i = 1$, $z_{i-1}$ and $\varphi_c(z_i)$ coalesce into a single $c$-free block receiving $\varphi_c^{b_1+\cdots+b_{i-1}}$, with the empty sum taken as $0$ when $i = 1$, acting on $z_{i-1}$ as $\varphi_c^{b_1+\cdots+b_{i-1}}$ and on $\varphi_c(z_i)$ as $\varphi_c^{b_1+\cdots+b_{i-1}+1} = \varphi_c^{b_1+\cdots+b_i}$). Hence every $u^{(i)}$ maps to the identical word
\[
\partial_c^{K-1}(u^{(i)}) = (K-1)!\, z_0 \varphi_c^{b_1}(z_1) \cdots \varphi_c^{b_1 + \cdots + b_t}(z_t).
\]
Summing against $b_i$ with $\sum_{i=1}^t b_i = K$ yields $\partial_c^K(u) = K!\, z_0 \varphi_c^{b_1}(z_1) \cdots \varphi_c^{b_1 + \cdots + b_t}(z_t)$. \qedhere
\end{itemize}
\end{proof}

\section{Unified Two-Dimensional Diagonal Subspace Bound}\label{sec:2d}

Both the non-quandle case and the minimal decomposable subrack case reduce, via Fourier-plane embeddings, to a $2$-dimensional braided vector space $(W, c_W)$ of diagonal type with matrix $q = \bigl(\begin{smallmatrix} 1 & \zeta \\ 1 & \mu \end{smallmatrix}\bigr)$ ($\zeta \neq 1$, $\mu \neq 0$). Since $q_{00} = 1$ and $q_{01} q_{10} = \zeta \neq 1$, the generalized Cartan entry satisfies $a_{01} = -\infty$, so both $\GKdim \BB(W, c_W) = \infty$ and $\dim_\kk \BB^n(W, c_W) \ge q(n)$ uniformly in $\mu$ already follow from Kharchenko's PBW theorem~\cite{Kha1999} (producing infinitely many distinct Lyndon PBW generators $y_k$ of degree $k+1$) and the diagonal-type classifications~\cite{AAH2019,AGI2025}. To keep the entire paper self-contained and completely independent of PBW or Weyl-groupoid machinery, we give a short direct proof using right skew derivations.

\begin{theorem}[Elementary lower bound for $2$D diagonal type]\label{thm:2d}
Let $(W, c_W)$ be a $2$-dimensional braided vector space over a field $\kk$ of characteristic~$0$ with basis $\{v_0, v_1\}$ and diagonal braiding
\begin{align*}
c_W(v_0 \otimes v_0) &= v_0 \otimes v_0, & c_W(v_1 \otimes v_0) &= v_0 \otimes v_1,\\
c_W(v_0 \otimes v_1) &= \zeta\, v_1 \otimes v_0, & c_W(v_1 \otimes v_1) &= \mu\, v_1 \otimes v_1,
\end{align*}
where $\zeta \in \kk^\times \setminus \{1\}$ and $\mu \in \kk^\times$ are arbitrary. Then for every $n \ge 0$,
\[
\dim_\kk \BB^n(W, c_W) \;\ge\; q(n),
\]
where $q(n)$ counts partitions of $n$ into distinct positive integers, so \mbox{$\GKdim \BB(W, c_W) = \infty$}.
\end{theorem}

\begin{proof}
Let $\sigma_0, \sigma_1 \in \Aut(T(W))$ be the graded algebra automorphisms defined by
\[
\sigma_0(v_0) = v_0, \quad \sigma_0(v_1) = \zeta v_1; \qquad \sigma_1(v_0) = v_0, \quad \sigma_1(v_1) = \mu v_1,
\]
so that $c_W(v_a \otimes v_b) = \sigma_a(v_b) \otimes v_a$ for all $a, b \in \{0, 1\}$. By the exact same Matsumoto factorization $S_n = (S_{n-1} \otimes \id_W) \circ \sum_{r=1}^n c_{n-1}\cdots c_r$ as in Lemma~\ref{lem:skew}(2), the linear operators $\partial_0, \partial_1 : T^n(W) \to T^{n-1}(W)$ determined by $\partial_a(1) := 0$, $\partial_a(v_b) = \delta_{ab}$, and the right skew-Leibniz rules
\[
\partial_a(u \cdot w) = u \cdot \partial_a(w) + \partial_a(u) \cdot \sigma_a(w) \qquad (a \in \{0, 1\},\; u, w \in T(W))
\]
satisfy $S_n(z) = S_{n-1}(\partial_0(z)) \otimes v_0 + S_{n-1}(\partial_1(z)) \otimes v_1$ and therefore descend to well-defined linear operators $\partial_0, \partial_1 : \BB^n(W, c_W) \to \BB^{n-1}(W, c_W)$ intertwining $\pi : T(W) \twoheadrightarrow \BB(W, c_W)$.

Define $y_0 := v_1 \in T^1(W)$ and recursively $y_k := v_0 y_{k-1} - \zeta y_{k-1} v_0 \in T^{k+1}(W)$ for all $k \ge 1$. Each $y_k$ has $(v_0, v_1)$-bidegree $(k, 1)$, so $\sigma_0(y_k) = \zeta y_k$ and $\sigma_1(y_k) = \mu y_k$. By induction on $k \ge 0$, in $T(W)$ we have $\partial_0(1) = 0$ and
\[
\partial_0(y_k) = 0, \qquad \partial_1(y_k) = (1 - \zeta)^k v_0^k \quad (k \ge 0), \qquad \partial_0(v_0^k) = k v_0^{k-1} \quad (k \ge 1).
\]
Indeed, $\partial_0(v_1) = 0$, $\partial_1(v_1) = 1$, and $\partial_0(v_0^k) = k v_0^{k-1}$ ($k \ge 1$) follow immediately from $\sigma_0(v_0) = v_0$; for $k \ge 1$,
\begin{align*}
\partial_0(y_k) &= \bigl(v_0 \partial_0(y_{k-1}) + \sigma_0(y_{k-1})\bigr) - \zeta\bigl(y_{k-1} + \partial_0(y_{k-1}) v_0\bigr) = \zeta y_{k-1} - \zeta y_{k-1} = 0,\\
\partial_1(y_k) &= \bigl(v_0 \partial_1(y_{k-1}) + 0\bigr) - \zeta\bigl(0 + \partial_1(y_{k-1}) v_0\bigr) = (1 - \zeta)^{k-1}(v_0^k - \zeta v_0^k) = (1 - \zeta)^k v_0^k.
\end{align*}

\medskip\noindent
\emph{Claim.} For every $r \ge 0$ and $n \ge 0$, the elements
\[
\bigl\{\pi(y_{k_1} y_{k_2} \cdots y_{k_r}) : 0 \le k_1 < k_2 < \cdots < k_r,\; \textstyle\sum_{j=1}^r (k_j + 1) = n\bigr\}
\]
are linearly independent in $\BB^n(W, c_W)$.

\smallskip\noindent
\emph{Proof of Claim.} Induct on $r$. For $r = 0$, $\pi(1) = 1 \neq 0$ in $\BB^0(W, c_W) = \kk$ (and the set is empty for $n > 0$). Let $r \ge 1$ and suppose for contradiction that there exists a nontrivial relation
\[
\sum_{0 \le k_1 < \cdots < k_r} c_{k_1, \dots, k_r}\, \pi(y_{k_1}\cdots y_{k_r}) = 0 \qquad \text{in } \BB^n(W, c_W).
\]
Set $M := \max\{k_r : c_{k_1,\dots,k_r} \neq 0\} \ge 0$. For any tuple $0 \le k_1 < \cdots < k_r$, applying the skew-Leibniz rule for $\partial_1$ yields
\[
\partial_1(y_{k_1}\cdots y_{k_r}) = \sum_{j=1}^r \mu^{r-j} (1 - \zeta)^{k_j}\, y_{k_1}\cdots y_{k_{j-1}} \cdot v_0^{k_j} \cdot y_{k_{j+1}}\cdots y_{k_r}.
\]
Because $\partial_0(y_i) = 0$ for every $i \ge 0$, the product rule for $\partial_0$ implies $\partial_0(u \cdot v_0^m \cdot w) = m \zeta^{d_1(w)} u \cdot v_0^{m-1} \cdot w$ for $m \ge 1$ (and $0$ for $m = 0$) whenever $\partial_0(u) = \partial_0(w) = 0$ and $w$ is homogeneous of $v_1$-degree $d_1(w)$. In particular, $\partial_0^M(u \cdot v_0^m \cdot w) = 0$ whenever $m < M$. Applying $\partial_0^M$ to $\partial_1(y_{k_1}\cdots y_{k_r})$ therefore annihilates every term with $k_j < M$:
\begin{itemize}
\item if $k_r < M$, then all $k_j < M$, so $\partial_0^M \partial_1(y_{k_1}\cdots y_{k_r}) = 0$;
\item if $k_r = M$, then since $k_1 < \cdots < k_{r-1} < k_r = M$, only the rightmost summand $j = r$ survives (where $r - j = 0$ and $w = 1$, so $\mu^0 = \zeta^0 = 1$), yielding
\[
\partial_0^M \partial_1(y_{k_1}\cdots y_{k_{r-1}} y_M) = M!\, (1 - \zeta)^M\, y_{k_1}\cdots y_{k_{r-1}}.
\]
\end{itemize}
Applying the well-defined operator $\partial_0^M \partial_1$ to our relation in $\BB^n(W, c_W)$ yields (with empty product $1$ when $r = 1$)
\[
M!\, (1 - \zeta)^M \sum_{0 \le k_1 < \cdots < k_{r-1} < M} c_{k_1,\dots,k_{r-1},M}\, \pi(y_{k_1}\cdots y_{k_{r-1}}) = 0 \qquad \text{in } \BB^{n-M-1}(W, c_W).
\]
Since $\operatorname{char}\kk = 0$ and $\zeta \neq 1$, $M!(1 - \zeta)^M \neq 0$, so by the inductive hypothesis for $r - 1$ all $c_{k_1,\dots,k_{r-1},M} = 0$, contradicting the choice of $M$. This proves the Claim.

\medskip
Finally, because $c_W$ preserves $(v_0, v_1)$-bidegree, $\BB^n(W, c_W) = \bigoplus_{r=0}^n \BB^{n-r, r}(W, c_W)$, with each $\pi(y_{k_1}\cdots y_{k_r})$ lying in the summand $\BB^{n-r, r}(W, c_W)$. Summing the Claim over all $r \ge 0$ shows that $\dim_\kk \BB^n(W, c_W)$ is at least the number of strictly increasing sequences $1 \le (k_1 + 1) < (k_2 + 1) < \cdots < (k_r + 1)$ summing to $n$, which equals $q(n)$. By the classical Hardy--Ramanujan asymptotic~\cite{HR1918,Andr1976}, $q(n) \sim \frac{1}{4\cdot 3^{1/4} n^{3/4}} e^{\pi\sqrt{n/3}}$ grows faster than every polynomial in $n$ (and elementarily, for any $D \ge 1$, every $D$-element subset of $\{1, \dots, \lfloor n/D \rfloor\}$ determines a distinct partition into distinct positive parts of some integer $k \le n$, giving $\sum_{k=0}^n q(k) \ge \binom{\lfloor n/D \rfloor}{D} = \Omega_D(n^D)$). Hence \mbox{$\GKdim \BB(W, c_W) = \infty$}.
\end{proof}

\begin{corollary}[Every finite non-quandle rack has $\GKdim \BB(X, \mathbf{1}) = \infty$]\label{cor:nonquandle}
Let $X$ be any finite rack (not necessarily indecomposable) that is not a quandle, i.e., there exists $x \in X$ with $x \trd x \neq x$. Then $\dim_\kk \BB^n(X, \mathbf{1}) \ge q(n)$ for all $n \ge 0$, and hence \mbox{$\GKdim \BB(X, \mathbf{1}) = \infty$}.
\end{corollary}

\begin{proof}
Pick $x \in X$ with $\varphi_x(x) = x \trd x \neq x$. Since $X$ is finite and $\varphi_x$ is bijective, the orbit $O := \{\varphi_x^j(x) : 0 \le j < d\}$ has size $d \ge 2$. By self-distributivity, $\varphi_{\varphi_x(x)} = \varphi_{x \trd x} = \varphi_x \varphi_x \varphi_x^{-1} = \varphi_x$, and by induction $\varphi_{\varphi_x^j(x)} = \varphi_x$ for all $j \ge 0$. Hence $\varphi_x^j(x) \trd \varphi_x^k(x) = \varphi_x^{k+1}(x)$, so $O \subseteq X$ is a subrack isomorphic to the cyclic permutation rack $C_d := (\ZZ/d\ZZ,\; j \trd k = k + 1 \bmod d)$.

By Lemma~\ref{lem:func}(1)--(2), we may extend scalars to assume $\kk$ contains a primitive $d$-th root of unity $\zeta \neq 1$, and it suffices to bound $\dim_\kk \BB^n(C_d, \mathbf{1})$. Writing $\{x_j : j \in \ZZ/d\ZZ\}$ for the standard basis of $V := \kk C_d$ (indices mod~$d$), set $v_0 := \sum_{j=0}^{d-1} x_j$ and $v_1 := \sum_{j=0}^{d-1} \zeta^{-j} x_j$ in $V$; they are linearly independent since $d \ge 2$ and $\zeta^{-1} \neq 1$ (their coefficients on $x_0, x_1$ have determinant $\zeta^{-1} - 1 \neq 0$). Direct computation from $c_V(x_i \otimes x_j) = x_{j+1} \otimes x_i$ yields
\begin{align*}
c_V(v_0 \otimes v_0) &= v_0 \otimes v_0, & c_V(v_1 \otimes v_0) &= v_0 \otimes v_1,\\
c_V(v_0 \otimes v_1) &= \zeta\, v_1 \otimes v_0, & c_V(v_1 \otimes v_1) &= \zeta\, v_1 \otimes v_1.
\end{align*}
Thus $W := \operatorname{span}_\kk(v_0, v_1) \hookrightarrow V$ (with $c_W := c_V|_{W \otimes W}$) is a $2$-dimensional braided subspace satisfying Theorem~\ref{thm:2d} with $\mu = \zeta$. By Lemma~\ref{lem:func}(2) and Theorem~\ref{thm:2d}, $\dim_\kk \BB^n(X, \mathbf{1}) \ge \dim_\kk \BB^n(C_d, \mathbf{1}) \ge \dim_\kk \BB^n(W, c_W) \ge q(n)$ for all $n \ge 0$, so \mbox{$\GKdim \BB(X, \mathbf{1}) = \infty$}.
\end{proof}

\section[Finite Indecomposable Quandles: Non-2-Engel Triples and Universal Recursion]{Finite Indecomposable Quandles: Non-2-Engel Triples\\and Universal Recursion}\label{sec:quandle}

We now turn to the non-diagonal heart of Question~25: finite indecomposable quandles. First, a short application of the classical Baer--Suzuki theorem produces a pair violating the $2$-Engel identity $[[x, y], y] = 1$ in $\Inn(Y)$---and hence a triple $(a, b, c := a \trd b)$ with $c \neq b$ and $b \trd c \neq c$---in every finite indecomposable quandle with more than one element, without assuming faithfulness or invoking CFSG.

\begin{lemma}[Existence of a non-$2$-Engel triple]\label{lem:baer-suzuki}
Let $(Y, \trd)$ be a finite indecomposable quandle with $|Y| > 1$ (not assumed faithful). Then there exist $a, b \in Y$ such that, setting $c := a \trd b$,
\[
c \neq b \qquad \text{and} \qquad b \trd c \neq c \quad \bigl(\text{equivalently, } c \trd (a \trd c) \neq a \trd c\bigr).
\]
\end{lemma}

\begin{proof}
First note the equivalence: because $\varphi_a$ is a bijection and $a \trd b = c$,
\[
b \trd c = c \;\Longleftrightarrow\; \varphi_a(b \trd c) = \varphi_a(c) \;\Longleftrightarrow\; (a \trd b) \trd (a \trd c) = a \trd c \;\Longleftrightarrow\; c \trd (a \trd c) = a \trd c.
\]
Suppose for contradiction that $b \trd (a \trd b) = a \trd b$ holds for \emph{all} $a, b \in Y$ (which holds automatically when $a \trd b = b$ since $Y$ is a quandle). Let $G := \Inn(Y) = \langle C \rangle \le \Sym(Y)$, where $C := \{\varphi_y : y \in Y\}$.

\begin{enumerate}
\item Because $\varphi_y \varphi_x \varphi_y^{-1} = \varphi_{y \trd x}$ and $G = \Inn(Y)$ acts transitively on $Y$, $C$ is a single conjugacy class generating the finite group $G$.
\item For any $x = \varphi_a, y = \varphi_b \in C$, the identity $b \trd (a \trd b) = a \trd b$ gives
\[
y (x y x^{-1}) y^{-1} = \varphi_b \varphi_{a \trd b} \varphi_b^{-1} = \varphi_{b \trd (a \trd b)} = \varphi_{a \trd b} = x y x^{-1}.
\]
Thus $y$ commutes with $x y x^{-1}$, hence with $[x, y] := x y x^{-1} y^{-1}$. By symmetry ($a \leftrightarrow b$), $x$ commutes with $[y, x] = [x, y]^{-1}$, hence with $[x, y]$. Therefore $[x, y] \in Z(\langle x, y \rangle)$, so $\langle x, y \rangle / Z(\langle x, y \rangle)$ is abelian and $\langle x, y \rangle$ is nilpotent of class at most~$2$ for all $x, y \in C$.
\item Every element of the conjugacy class $C$ has the same finite order $m$. Since $G = \langle C \rangle$ acts transitively on $|Y| > 1$, we have $G \neq \{\id_Y\}$ and hence $m \ge 2$. For each prime $p \mid m$, write $m = p^e r_p$ with $\gcd(p, r_p) = 1$, and set $C_p := \{x^{r_p} : x \in C\}$. Then $C_p$ is a conjugacy class of $p$-elements of $G$. For any $x, y \in C$, since $\langle x, y \rangle$ is a finite nilpotent group, the $p$-elements $x^{r_p}$ and $y^{r_p}$ lie in its unique Sylow $p$-subgroup, so $\langle x^{r_p}, y^{r_p} \rangle$ is a $p$-group.
\item By the classical Baer--Suzuki theorem~\cite{Baer1957,Suz1965} (see~\cite[Theorem~2.12]{Isa2008} for an elementary self-contained proof without CFSG, which yields $\langle C_p \rangle \le \FF(G)$, the Fitting subgroup of $G$), each normal subgroup $\langle C_p \rangle \trianglelefteq G$ is generated by $p$-elements inside the nilpotent group $\FF(G)$, hence is a normal $p$-subgroup and satisfies $\langle C_p \rangle \le O_p(G)$ (the largest normal $p$-subgroup of $G$) for every prime $p \mid m$. Since each $x \in C$ is the product of its primary parts $x_p \in \langle x^{r_p} \rangle$ (by the Chinese Remainder Theorem on $\langle x \rangle \cong \ZZ/m\ZZ$), we obtain
\[
G = \langle C \rangle \le \prod_{p \mid m} \langle C_p \rangle \le \prod_{p \mid m} O_p(G) \le \FF(G).
\]
Thus $G$ is a finite nilpotent group.
\item Because $G = \langle C \rangle$ is generated by a single conjugacy class, its abelianization $G/[G, G]$ is cyclic. For a finite nilpotent group $G$, $[G, G] \le \Phi(G)$ (the Frattini subgroup), so $G/\Phi(G)$ is cyclic, whence $G$ itself is cyclic and therefore abelian.
\item Finally, since $G$ is abelian and acts transitively on $Y$, for any $x, y \in Y$ choose $g \in G$ with $g(x) = y$. Because $g$ is a quandle automorphism (since $\Inn(Y) \le \Aut(Y)$), $\varphi_y = \varphi_{g(x)} = g \varphi_x g^{-1} = \varphi_x$. Hence $\varphi_x(y) = \varphi_y(y) = y$ (as $Y$ is a quandle) for all $x, y \in Y$, forcing $G = \{\id_Y\}$, which contradicts transitivity of $G$ on $|Y| > 1$. \qedhere
\end{enumerate}
\end{proof}

\begin{theorem}[Universal super-polynomial filtration recursion for finite quandles]\label{thm:quandle}
Let $(Y, \trd)$ be a finite quandle containing elements $a, b \in Y$ such that, setting $c := a \trd b$,
\[
c \neq b \qquad \text{and} \qquad c \trd (a \trd c) \neq a \trd c.
\]
(By Lemma~\ref{lem:baer-suzuki}, every finite indecomposable quandle $Y$ with $|Y| > 1$ satisfies these hypotheses.) Let $S := Y \setminus \{c\}$, $V_n := \operatorname{span}_\kk\{\pi(w) : w \in S^n\} \subseteq \BB^n(Y, \mathbf{1})$, and $g(n) := \dim_\kk V_n < \infty$ (with $g(0) = 1$). Then $g(1) \ge 1$, and for every integer $n \ge 2$,
\[
g(n) \;\ge\; \sum_{m = 0}^{\lfloor (n - 2)/2 \rfloor} g(m).
\]
Consequently, writing $x_+ := \max(x, 0)$ and defining $A_0 := 0$ and $A_{D+1} := 2 A_D + 4$ (so $A_D = 4(2^D - 1) = 2^{D+2} - 4$ for all $D \ge 0$), we have for every $D \ge 0$ and every $n \ge 0$:
\[
g(n) \;\ge\; \frac{(n - A_D)_+^D}{D!\, 2^{D(D + 1)/2}} \qquad \bigl(\text{with } 0^0 := 1 \text{ at } D = 0\bigr).
\]
In particular, $\log \dim_\kk \BB^n(Y, \mathbf{1}) \ge \log g(n) \ge \bigl(\frac{1}{2\log 2} - o(1)\bigr)(\log n)^2$ as $n \to \infty$, and hence
\[
\GKdim \BB(Y, \mathbf{1}) = \infty.
\]
\end{theorem}

Figure~\ref{fig:mechanism} illustrates the geometry of a non-$2$-Engel triple on the dihedral quandle $\DD_3$ together with the consecutive-covering and $\Phi_k$-decoding mechanism proved below.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth, font=\small]

\begin{scope}[shift={(0, 4.25)}]
  \node[anchor=west, font=\bfseries\small] at (-0.2, 2.48) {(a) Non-$2$-Engel triple on $\DD_3$ and consecutive covering $U_r \cup U_{r+1} = S$};

  \coordinate (V1) at (1.55, 1.902);
  \coordinate (V2) at (0.25, -0.350);
  \coordinate (V3) at (2.85, -0.350);
  \coordinate (M1) at ($(V2)!0.5!(V3)$);
  \coordinate (M2) at ($(V1)!0.5!(V3)$);
  \coordinate (M3) at ($(V1)!0.5!(V2)$);

  \fill[MechBlueLight!55] (V1) -- (V2) -- (V3) -- cycle;
  \draw[MechBlue!80!black, line width=1.1pt] (V1) -- (V2) -- (V3) -- cycle;

  \draw[MechBlue, dashed, line width=1.0pt] ($(V1)!-0.14!(M1)$) -- ($(V1)!1.15!(M1)$) node[below, font=\scriptsize\bfseries, text=MechBlue] {$a$};
  \draw[MechPurple, dashed, line width=1.0pt] ($(V2)!-0.14!(M2)$) -- ($(V2)!1.16!(M2)$) node[above right, font=\scriptsize\bfseries, text=MechPurple] {$b$};
  \draw[MixedGold, dashed, line width=1.0pt] ($(V3)!-0.14!(M3)$) -- ($(V3)!1.16!(M3)$) node[above left, font=\scriptsize\bfseries, text=MixedGold] {$c$};

  \node[align=left, font=\scriptsize, fill=white, draw=black!25, rounded corners=2.5pt, inner sep=4.2pt, anchor=west] at (3.90, 0.72) {
    $c := a \trd b \neq b$, \quad $e := a \trd c = b$\\[2pt]
    $\varphi_c(e) = c \trd b = a \neq e$\\[3pt]
    For every $r \ge 1$, $\varphi_c^{r+1}(e) \neq \varphi_c^r(e)$:\\
    $U_r = S \setminus \{\varphi_c^r(e)\}$, $U_{r+1} = S \setminus \{\varphi_c^{r+1}(e)\}$\\[2pt]
    Hence $\boldsymbol{U_r \cup U_{r+1} = S}$ for all $r \ge 1$.
  };

  \begin{scope}[shift={(9.85, -0.05)}]
    \draw[black!50, rounded corners=3pt, fill=MechBlueLight!25] (0, -0.35) rectangle (4.95, 1.82);
    \node[font=\scriptsize\bfseries, anchor=north] at (2.48, 1.74) {Consecutive cover of $S = Y \setminus \{c\}$};
    \fill[MechBlue!22, rounded corners=2pt] (0.16, 0.68) rectangle (4.79, 1.24);
    \draw[MechBlue, line width=0.8pt, rounded corners=2pt] (0.16, 0.68) rectangle (4.79, 1.24);
    \node[font=\scriptsize, text=MechBlue!90!black] at (2.48, 0.96) {$U_r = S \setminus \{\varphi_c^r(e)\}$ (misses $\varphi_c^r(e)$)};

    \fill[MechPurple!18, rounded corners=2pt] (0.16, -0.18) rectangle (4.79, 0.38);
    \draw[MechPurple, line width=0.8pt, rounded corners=2pt] (0.16, -0.18) rectangle (4.79, 0.38);
    \node[font=\scriptsize, text=MechPurple!90!black] at (2.48, 0.10) {$U_{r+1} = S \setminus \{\varphi_c^{r+1}(e)\}$ (distinct)};
  \end{scope}
\end{scope}

\draw[black!20, thin] (-0.2, 3.18) -- (14.75, 3.18);

\begin{scope}[shift={(0, 0)}]
  \node[anchor=west, font=\bfseries\small] at (-0.2, 2.78) {(b) Proof mechanism: word encoding $w_k(v) \in S^n$ and $\Phi_k$-decoding (Theorem~\ref{thm:quandle})};

  \node[draw=MechBlue, fill=MechBlueLight, rounded corners=3pt, inner sep=4.5pt, anchor=west, font=\footnotesize, align=left] (w1) at (0.15, 1.96) {
    $w_k(v) \;=\; {\color{MechBlue}\boldsymbol{a}}\,{\color{MechPurple}b^{r_1}}\, u_1\, {\color{MechPurple}b^{r_2-r_1}}\, u_2 \cdots {\color{MechPurple}b^{r_m-r_{m-1}}}\, u_m\, {\color{MechPurple}b^{k-r_m}} \;\in\; S^n$\\[1.5pt]
    \scriptsize\color{black!75} ($\pi(w_k(v)) \in W_{n,k}$, $m \ge 1$, $r_1 \in \{1, 2\}$, $r_i - r_{i-1} \in \{0, 1\}$ for $i \ge 2$)
  };

  \draw[->, line width=1.2pt, MechBlue] (1.65, 1.38) -- (1.65, 0.78) node[midway, right=5pt, font=\scriptsize, align=left] {$\partial_a$: deleting the leading $a$ turns all $k$ copies of $b$ into $c$ ($\varphi_a(b) = c$);\\deleting any internal $a$ produces $\le k - 1$ copies of $c$ (annihilated by $\partial_c^k$).};

  \node[draw=MixedGold, fill=MixedGoldLight, rounded corners=3pt, inner sep=4.5pt, anchor=west, font=\footnotesize] (w2) at (0.15, 0.38) {
    $\partial_a(w_k(v)) \;=\; {\color{MixedGold}\boldsymbol{c}^{r_1}}\, \varphi_a(u_1)\, {\color{MixedGold}\boldsymbol{c}^{r_2-r_1}} \cdots {\color{MixedGold}\boldsymbol{c}^{r_m-r_{m-1}}}\, \varphi_a(u_m)\, {\color{MixedGold}\boldsymbol{c}^{k-r_m}} \;+\; (\text{terms with } \#_c \le k-1)$
  };

  \draw[->, line width=1.2pt, MixedGold!90!black] (1.65, -0.04) -- (1.65, -0.68) node[midway, right=5pt, font=\scriptsize, align=left] {$\frac{1}{k!}\,\partial_c^k$ (Lemma~\ref{lem:skew}(3)): kills all $\#_c \le k-1$ terms and erases all $k$ copies of $c$,\\twisting each $\varphi_a(u_i)$ by $\varphi_c^{r_i}$ back to $v_i$.};

  \node[draw=MechPurple, fill=MechPurpleLight, rounded corners=3pt, inner sep=4.5pt, anchor=west, font=\footnotesize] (w3) at (0.15, -1.10) {
    $\Phi_k\bigl(\pi(w_k(v))\bigr) \;=\; \pi(v_1 v_2 \cdots v_m) \;=\; \pi(v) \;\in\; V_m \quad \Longrightarrow \quad \dim_\kk(W_{n,k}/W_{n,k-1}) \;\ge\; g(m)$
  };
\end{scope}

\end{tikzpicture}
\caption{Proof-mechanism diagram for finite indecomposable quandles (Lemma~\ref{lem:baer-suzuki} and Theorem~\ref{thm:quandle}). \textbf{(a)}~On the dihedral quandle $\DD_3$ of reflections of an equilateral triangle, $(a, b, c)$ is a non-$2$-Engel triple ($c = a \trd b \neq b$ and $\varphi_c(e) \neq e$ for $e = a \trd c$), so consecutive punctured sets $U_r = S \setminus \{\varphi_c^r(e)\}$ and $U_{r+1} = S \setminus \{\varphi_c^{r+1}(e)\}$ cover the entire reduced alphabet $S = Y \setminus \{c\}$ for every $r \ge 1$. \textbf{(b)}~With $W_{n,k}$ denoting the span of $\pi(w)$ for words $w \in S^n$ having $\#_b(w) \le k$, every word $v \in S^m$ ($m \le \lfloor (n-2)/2 \rfloor$) encodes into a length-$n$ word $w_k(v) \in S^n$ with $\pi(w_k(v)) \in W_{n,k}$ that $\Phi_k = \frac{1}{k!}\partial_c^k \circ \partial_a$ decodes back to $\pi(v)$, while $\Phi_k(W_{n,k-1}) = \{0\}$.}
\label{fig:mechanism}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:quandle}]
Write $V := \kk Y$. We proceed in three steps.

\medskip\noindent
\emph{Step 1: Element separations and consecutive alphabet covering.}
The three elements $a, b, c$ are pairwise distinct: $c \neq b$ by assumption; $a \neq b$ because $a \trd b = c \neq b = b \trd b$; and since $a \neq b$, injectivity of $\varphi_a$ gives $a = \varphi_a(a) \neq \varphi_a(b) = c$. Thus $a, b \in S = Y \setminus \{c\}$, and $\partial_a(\pi(a)) = 1 \neq 0$ gives $g(1) \ge 1$.

Set $B := S \setminus \{b\} = Y \setminus \{b, c\}$ (so $a \in B$) and $e := a \trd c = \varphi_a(c)$. Since $\varphi_a(b) = c$ and $b \neq c$, injectivity of $\varphi_a$ gives $e \neq c$, so $e \in S$, and $\varphi_a$ restricts to a bijection $\varphi_a : B \xrightarrow{\sim} S \setminus \{e\}$. For each integer $r \ge 1$, set $U_r := \varphi_c^r(\varphi_a(B)) = S \setminus \{\varphi_c^r(e)\}$ (using $\varphi_c(S) = S$). Because $\varphi_c(e) = c \trd (a \trd c) \neq a \trd c = e$ and $\varphi_c^r$ is a bijection on $S$, we have $\varphi_c^{r+1}(e) = \varphi_c^r(\varphi_c(e)) \neq \varphi_c^r(e)$ for every $r \ge 1$, and therefore
\[
U_r \cup U_{r+1} = S \qquad \text{for every } r \ge 1.
\]

\medskip\noindent
\emph{Step 2: Filtration and decoding operators $\Phi_k$.}
Fix $n \ge 2$. For each $k \in \{0, 1, \dots, n\}$, define an increasing filtration of the finite-dimensional space $V_n$ by
\[
W_{n, k} := \operatorname{span}_\kk\bigl\{\pi(w) : w \in S^n,\; \#_b(w) \le k\bigr\} \subseteq V_n, \qquad W_{n, -1} := \{0\}.
\]
For each $k \in \{1, \dots, n - 1\}$, consider the well-defined linear operator (by Lemma~\ref{lem:skew}(2), using $\operatorname{char}\kk = 0$)
\[
\Phi_k := \frac{1}{k!}\, \partial_c^k \circ \partial_a : \BB^n(Y, \mathbf{1}) \longrightarrow \BB^{n - 1 - k}(Y, \mathbf{1}).
\]
\begin{itemize}
\item \emph{Upper-triangular vanishing ($\Phi_k(W_{n, k-1}) = \{0\}$ for all $k \ge 1$):} Let $w \in S^n$ satisfy $\#_b(w) \le k - 1$. Since $w$ contains zero occurrences of $c$ and $\varphi_a^{-1}(c) = b$ is the unique element of $Y$ mapped to $c$ by $\varphi_a$, every word appearing in $\partial_a(w)$ contains at most $\#_b(w) \le k - 1$ occurrences of $c$. By Lemma~\ref{lem:skew}(3) (since $c \trd c = c$), $\partial_c^k(\partial_a(w)) = 0$ identically in $T^{n-1-k}(V)$, hence $\Phi_k(\pi(w)) = 0$. Thus $\Phi_k(W_{n, k-1}) = \{0\}$.
\item \emph{Surjectivity onto $V_m$ when $0 \le m := n - 1 - k \le \lfloor (n - 2)/2 \rfloor$:} Notice that $0 \le m \le \lfloor (n - 2)/2 \rfloor$ implies $k = n - 1 - m \ge n/2 \ge 1$, and for $m \ge 1$ we have $m \le \lfloor (n - 2)/2 \rfloor \iff 2m \le n - 2 = k + m - 1 \iff k \ge m + 1$.
  \begin{itemize}
  \item If $m = 0$ (so $k = n - 1 \ge 1$), let $w_{n-1}(\emptyset) := a b^{n-1} \in S^n$ (with $\#_b = n - 1 = k$). Then $\partial_a(a b^{n-1}) = c^{n-1}$ (only the leading $a$ occurs), so by Lemma~\ref{lem:skew}(3), $\Phi_{n-1}(\pi(a b^{n-1})) = \frac{1}{(n-1)!}\partial_c^{n-1}(\pi(c^{n-1})) = \pi(1) = 1$, giving $\Phi_{n-1}(W_{n, n-1}) \supseteq V_0 = \kk$.
  \item If $m \ge 1$ (so $k \ge m + 1 \ge 2$), take any word $v = v_1 v_2 \cdots v_m \in S^m$. Choose non-decreasing integers $r_1 \le r_2 \le \cdots \le r_m$ recursively: pick $r_1 \in \{1, 2\}$ with $v_1 \in U_{r_1}$ (since $U_1 \cup U_2 = S$), and for $2 \le i \le m$, pick $r_i \in \{r_{i-1}, r_{i-1} + 1\}$ with $v_i \in U_{r_i}$ (since $U_{r_{i-1}} \cup U_{r_{i-1} + 1} = S$), so that
  \[
  1 \le r_1 \le r_2 \le \cdots \le r_m \le m + 1 \le k,
  \]
  with $r_i - r_{i-1} \in \{0, 1\}$ ($2 \le i \le m$) and $k - r_m \ge 0$. For each $1 \le i \le m$, since $v_i \in U_{r_i} = \varphi_c^{r_i}(\varphi_a(B))$, set $u_i := \varphi_a^{-1}(\varphi_c^{-r_i}(v_i)) \in B$, so $\varphi_c^{r_i}(\varphi_a(u_i)) = v_i$. Form the length-$n$ word (allowing empty blocks $b^0 = 1$ when $r_i = r_{i-1}$ or $k = r_m$)
  \[
  w_k(v) := a\, b^{r_1}\, u_1\, b^{r_2 - r_1}\, u_2 \cdots b^{r_m - r_{m-1}}\, u_m\, b^{k - r_m} \;\in\; S^{1 + k + m} = S^n.
  \]
  Because $a \in B$ and every $u_i \in B = S \setminus \{b\}$, we have $w_k(v) \in S^n$ and $\#_b(w_k(v)) = r_1 + \sum_{i=2}^m (r_i - r_{i-1}) + (k - r_m) = k$, so $\pi(w_k(v)) \in W_{n, k}$.

  Compute $\partial_a(w_k(v))$ from the definition in Lemma~\ref{lem:skew}:
  \begin{enumerate}
  \item Deleting the leading $a$ (position~$1$) produces
  \[
  w' := c^{r_1}\, \varphi_a(u_1)\, c^{r_2 - r_1}\, \varphi_a(u_2) \cdots c^{r_m - r_{m-1}}\, \varphi_a(u_m)\, c^{k - r_m},
  \]
  which has exact $c$-count $k$ (since $\varphi_a(b) = c$ and $\varphi_a(B) = S \setminus \{e\} \subseteq Y \setminus \{c\}$). Grouping any consecutive letters $\varphi_a(u_i)$ separated by $c^0$ into a single $c$-free word in $(Y \setminus \{c\})^*$ puts $w'$ into the exact $b_j \ge 1$ block form of Lemma~\ref{lem:skew}(3), with the total number of copies of $c$ to the left of $\varphi_a(u_i)$ equal to $r_1 + \sum_{j=2}^i (r_j - r_{j-1}) = r_i$. Since $\varphi_c$ is a graded algebra automorphism of $T(V)$, Lemma~\ref{lem:skew}(3) gives
  \[
  \frac{1}{k!}\, \partial_c^k(w') = \varphi_c^{r_1}(\varphi_a(u_1)) \cdots \varphi_c^{r_m}(\varphi_a(u_m)) = v_1 \cdots v_m = v.
  \]
  \item Deleting any internal occurrence of $a$ (necessarily at some $u_i = a$, $1 \le i \le m$) leaves $r_i \ge r_1 \ge 1$ copies of $b$ to its left untouched and only $k - r_i \le k - 1$ copies of $b$ to its right, hence produces a word with exact $c$-count $k - r_i \le k - 1$, which is annihilated by $\partial_c^k$ via Lemma~\ref{lem:skew}(3).
  \end{enumerate}
  Applying $\Phi_k = \frac{1}{k!}\partial_c^k \circ \partial_a$ therefore gives $\Phi_k(\pi(w_k(v))) = \pi(v)$, so $\Phi_k(W_{n, k}) \supseteq V_m$.
  \end{itemize}
\end{itemize}

\medskip\noindent
\emph{Step 3: Telescoping and universal super-polynomial lower bound.}
Since $V_n$ is finite-dimensional and $\Phi_k(W_{n, k-1}) = \{0\}$ for all $k \ge 1$, $\Phi_k|_{W_{n, k}}$ factors through $W_{n, k} / W_{n, k-1}$, giving $\dim_\kk(W_{n, k} / W_{n, k-1}) \ge \dim_\kk \Phi_k(W_{n, k}) \ge g(n - 1 - k)$ for every $k$ with $0 \le n - 1 - k \le \lfloor (n - 2)/2 \rfloor$ (each such $k$ satisfies $k \ge 1$). Summing over $k$ yields, for every $n \ge 2$,
\[
g(n) = \dim_\kk V_n = \sum_{k=0}^n \dim_\kk(W_{n, k} / W_{n, k-1}) \;\ge\; \sum_{m = 0}^{\lfloor (n - 2)/2 \rfloor} g(m).
\]
Set $A_0 := 0$ and $A_{D+1} := 2 A_D + 4$, so $A_D = 4(2^D - 1) = 2^{D+2} - 4 < 2^{D+2}$ for all $D \ge 0$. We prove by induction on $D \ge 0$ that for every $n \ge 0$,
\[
g(n) \;\ge\; \frac{(n - A_D)_+^D}{D!\, 2^{D(D + 1)/2}}.
\]
\begin{itemize}
\item \emph{Base $D = 0$:} With $0^0 := 1$, the right-hand side is $1$ for all $n \ge 0$; indeed $g(0) = 1$, $g(1) \ge 1$ (from Step~1), and the recursion gives $g(n) \ge g(0) = 1$ for all $n \ge 2$.
\item \emph{Step $D \to D + 1$:} If $n \le A_{D+1}$, then $(n - A_{D+1})_+ = 0 \le g(n)$. If $n > A_{D+1} = 2 A_D + 4$ (hence $n \ge 5 > 2$), set $M := \lfloor (n - 2)/2 \rfloor \ge \frac{n - 3}{2} > \frac{n}{2} - 2 > A_D$, so $L := M - A_D$ is a positive integer satisfying $L \ge \frac{n}{2} - 2 - A_D = \frac{n - (2 A_D + 4)}{2} = \frac{n - A_{D+1}}{2} > 0$. By the inductive hypothesis and $\sum_{j=1}^L j^D \ge \int_0^L t^D\, dt = \frac{L^{D+1}}{D+1}$ (since $t \mapsto t^D$ is non-decreasing on $[0, \infty)$),
\begin{align*}
g(n) &\ge \sum_{m = A_D + 1}^M g(m) \ge \frac{1}{D!\, 2^{D(D+1)/2}} \sum_{j=1}^L j^D\\
&\ge \frac{L^{D+1}}{(D+1)!\, 2^{D(D+1)/2}} \ge \frac{(n - A_{D+1})^{D+1}}{(D+1)!\, 2^{(D+1)(D+2)/2}}.
\end{align*}
\end{itemize}
Finally, for all sufficiently large $n$, choose $D := \bigl\lfloor \frac{\log n}{\log 2} - \sqrt{\log n} \bigr\rfloor \ge 1$. Then
\[
A_D < 2^{D + 2} \le 4 n \cdot 2^{-\sqrt{\log n}} = o(n),
\]
so $n - A_D = (1 - o(1))n$ and $\log(D!) = O(D \log D) = O((\log n)(\log\log n)) = o((\log n)^2)$. Taking logarithms gives
\begin{align*}
\log \dim_\kk \BB^n(Y, \mathbf{1}) &\ge \log g(n) \ge D\log(n - A_D) - \frac{D(D+1)}{2}\log 2 - \log(D!)\\
&= \left(\frac{1}{2\log 2} - o(1)\right)(\log n)^2,
\end{align*}
and in particular $\GKdim \BB(Y, \mathbf{1}) = \infty$.
\end{proof}

\section{Proofs of the Main Theorems}\label{sec:mainproofs}

\begin{proof}[Proof of Corollary~\ref{cor:q25}]
Let $X$ be a finite indecomposable rack with $1 < |X| < \infty$.
\begin{itemize}
\item If $X$ is \emph{not} a quandle, Corollary~\ref{cor:nonquandle} yields $\dim_\kk \BB^n(X, \mathbf{1}) \ge q(n)$ for all $n \ge 0$, hence \mbox{$\GKdim \BB(X, \mathbf{1}) = \infty$}.
\item If $X$ \emph{is} a quandle, Lemma~\ref{lem:baer-suzuki} gives $a, b \in X$ with $c = a \trd b \neq b$ and $c \trd (a \trd c) \neq a \trd c$, so Theorem~\ref{thm:quandle} yields the uniform bound $\log \dim_\kk \BB^n(X, \mathbf{1}) \ge (\frac{1}{2\log 2} - o(1))(\log n)^2$ and \mbox{$\GKdim \BB(X, \mathbf{1}) = \infty$}. \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dichotomy}]
\mbox{}
\begin{itemize}
\item $(3) \implies (2)$: If $X$ is a trivial rack, then $c_V(x \otimes y) = y \otimes x$ is the ordinary flip on $V = \kk X$, so $S_n = \sum_{w \in \Sn_n} w$ is the classical symmetrizer; using $\operatorname{char}\kk = 0$, we obtain $\BB(X, \mathbf{1}) \cong \kk[x : x \in X]$, which has $\dim_\kk \BB^n = \binom{n + |X| - 1}{|X| - 1}$ and $\GKdim = |X|$.
\item $(2) \implies (1)$: Immediate since $|X| < \infty$.
\item $(1) \implies (3)$: Suppose for contradiction that $X$ is a finite \emph{non-trivial} rack ($\exists\, x, y \in X$ with $x \trd y \neq y$). Choose a minimal non-trivial subrack $X_0 \subseteq X$ with respect to inclusion. By Lemma~\ref{lem:func}(2), $\dim_\kk \BB^n(X, \mathbf{1}) \ge \dim_\kk \BB^n(X_0, \mathbf{1})$ for all $n \ge 0$ and $\GKdim \BB(X, \mathbf{1}) \ge \GKdim \BB(X_0, \mathbf{1})$, so it suffices to show \mbox{$\GKdim \BB(X_0, \mathbf{1}) = \infty$}.
  \begin{itemize}
  \item \emph{Subcase (i): $X_0$ is indecomposable.} Since $X_0$ is non-trivial, $|X_0| > 1$, so Corollary~\ref{cor:q25} gives \mbox{$\GKdim \BB(X_0, \mathbf{1}) = \infty$} (and one of its two explicit degreewise lower bounds).
  \item \emph{Subcase (ii): $X_0$ is decomposable.} Then $X_0 = X_1 \sqcup X_2$ for two proper nonempty $\Inn(X_0)$-invariant subsets $X_1, X_2 \subsetneq X_0$, which are therefore proper subracks of $X_0$. By minimality of $X_0$, both $X_1$ and $X_2$ are trivial racks ($x \trd x' = x'$ for all $x, x' \in X_1$ and $y \trd y' = y'$ for all $y, y' \in X_2$). Since $X_0$ is non-trivial, swapping $X_1$ and $X_2$ if necessary, there exist $a \in X_1$ and $b \in X_2$ with $a \trd b \neq b$.

  Let $X_1' := \Inn(X_0) \cdot a \subseteq X_1$ be the $\Inn(X_0)$-orbit of $a$. We claim that every $a' \in X_1'$ satisfies $\varphi_{a'}|_{X_2} = \varphi_a|_{X_2}$. Indeed, for any $x \in X_1$ and $w \in X_0$, consider $w \trd x \in X_1$:
  \begin{itemize}
  \item if $w \in X_1$, triviality of $X_1$ gives $w \trd x = x$, so $\varphi_{w \trd x}|_{X_2} = \varphi_x|_{X_2}$;
  \item if $w \in X_2$, triviality of $X_2$ gives $\varphi_w|_{X_2} = \id_{X_2}$ and $\varphi_w^{-1}|_{X_2} = \id_{X_2}$, so for every $z \in X_2$ (noting $\varphi_x(z) \in X_2$ by $\Inn(X_0)$-invariance of $X_2$),
  \[
  (w \trd x) \trd z = \varphi_w\bigl(\varphi_x(\varphi_w^{-1}(z))\bigr) = \varphi_w\bigl(\varphi_x(z)\bigr) = \varphi_x(z) = x \trd z.
  \]
  \end{itemize}
  Since $X_0$ is finite, every $\varphi_w^{-1}$ is a positive power of $\varphi_w$, so induction along words in $\Inn(X_0)$ proves $\varphi_{a'}|_{X_2} = \varphi_a|_{X_2}$ for all $a' \in X_1'$.

  Set $V := \kk X_0$, let $\sigma := \varphi_a|_{X_2} \in \Sym(X_2)$, and let $X_2' := \{\sigma^j(b) : 0 \le j < d\} \subseteq X_2$ be the $\sigma$-orbit of $b$ ($d \ge 2$ since $\sigma(b) = a \trd b \neq b$). Extending scalars via Lemma~\ref{lem:func}(1) to assume $\kk$ contains a primitive $d$-th root of unity $\zeta \neq 1$, define two linearly independent vectors in $V$ (with disjoint supports $X_1' \subseteq X_1$ and $X_2' \subseteq X_2$):
  \[
  v_0 := \sum_{a' \in X_1'} a', \qquad v_1 := \sum_{j=0}^{d-1} \zeta^{-j}\, \sigma^j(b), \qquad W := \operatorname{span}_\kk(v_0, v_1) \subseteq V.
  \]
  Direct computation on $V \otimes V$ (using triviality of $X_1'$ and $X_2'$, $\Inn(X_0)$-invariance of $X_1'$ so each $\varphi_{\sigma^j(b)}$ permutes $X_1'$ and fixes $v_0$, and $\varphi_{a'}|_{X_2'} = \sigma$ for every $a' \in X_1'$) yields\nopagebreak
  \begin{align*}
  c_V(v_0 \otimes v_0) &= v_0 \otimes v_0, \qquad c_V(v_1 \otimes v_1) = v_1 \otimes v_1,\\
  c_V(v_1 \otimes v_0) &= \sum_{j=0}^{d-1} \zeta^{-j} \sum_{a' \in X_1'} \bigl(\sigma^j(b) \trd a'\bigr) \otimes \sigma^j(b) = v_0 \otimes v_1,\\
  c_V(v_0 \otimes v_1) &= \sum_{a' \in X_1'} \sum_{j=0}^{d-1} \zeta^{-j} \bigl(a' \trd \sigma^j(b)\bigr) \otimes a' = \sum_{a' \in X_1'} \sum_{j=0}^{d-1} \zeta^{-j} \sigma^{j+1}(b) \otimes a' = \zeta\, v_1 \otimes v_0.
  \end{align*}
  Thus $W \hookrightarrow V$ (with $c_W := c_V|_{W \otimes W}$) is a $2$-dimensional braided subspace satisfying Theorem~\ref{thm:2d} with $\mu = 1$. By Lemma~\ref{lem:func}(2) and Theorem~\ref{thm:2d}, $\dim_\kk \BB^n(X_0, \mathbf{1}) \ge q(n)$ for all $n \ge 0$, so \mbox{$\GKdim \BB(X_0, \mathbf{1}) = \infty$}. \qedhere
  \end{itemize}
\end{itemize}
\end{proof}

\section{Discussion}\label{sec:discussion}

\subsection{Sharpness of \texorpdfstring{$\lambda = 1$}{lambda = 1} and characteristic 0}\label{subsec:sharpness}

\begin{remark}\label{rem:sharpness}
Both hypotheses $\lambda = 1$ and $\operatorname{char}\kk = 0$ in Theorem~\ref{thm:dichotomy} are sharp. In every positive characteristic $\operatorname{char}\kk = p > 0$, even a trivial rack $X$ satisfies $S_p(x^p) = p!\, x^p = 0$, yielding the finite-dimensional truncated polynomial algebra $\BB(X, \mathbf{1}) \cong \kk[x : x \in X]/(x^p : x \in X)$ of dimension $p^{|X|}$ and $\GKdim = 0$ (breaking $(1) \iff (2)$ in Theorem~\ref{thm:dichotomy}). Moreover, when the constant cocycle $\mathbf{1}$ is replaced by $\mathbf{-1}$ in characteristic~$0$, the smallest non-trivial indecomposable quandle $\DD_3$ yields the Fomin--Kirillov algebra $\BB(\DD_3, \mathbf{-1}) = \FK_3$~\cite{FK1999,MS2000} of total dimension~$12$ and $\GKdim = 0$---and likewise at $\lambda = 1 = -1$ in $\operatorname{char}\kk = 2$, where $\BB(\DD_3, \mathbf{1})$ is the characteristic-$2$ specialization of $\FK_3$ (still of dimension~$12$ and $\GKdim = 0$), breaking both $(1) \iff (3)$ and Corollary~\ref{cor:q25}. (In odd positive characteristic $\operatorname{char}\kk = p \ge 3$, whether $\GKdim \BB(\DD_3, \mathbf{1}) = \infty$ remains open.)

Structurally, for any constant cocycle $\lambda \in \kk^\times$ (braiding \mbox{$c_\lambda(x \otimes y) = \lambda (x \trd y) \otimes x$}), the Matsumoto factorization gives the $\lambda$-deformed right skew derivation $\partial_y(x_1 \cdots x_n) = \sum_{x_r = y} \lambda^{n - r} x_1 \cdots x_{r-1} \cdot \varphi_y(x_{r+1}\cdots x_n)$. Whenever $c \trd c = c$, Lemma~\ref{lem:skew}(3) generalizes to
\[
\partial_c^K(u) = \lambda^{N_{\mathrm{inv}}(u)}\, [K]_\lambda!\, z_0 \cdot \varphi_c^{b_1}(z_1) \cdots \varphi_c^{b_1+\cdots+b_t}(z_t),
\]
where $[K]_\lambda! := \prod_{j=1}^K (1 + \lambda + \cdots + \lambda^{j-1})$ is the $\lambda$-factorial and $N_{\mathrm{inv}}(u) := \sum_{j=1}^t (b_1+\cdots+b_j)|z_j|$ counts the pairs of positions $(p, q)$ in $u$ with $p < q$, $u_p = c$, and $u_q \neq c$. Whenever $\lambda \in \GG_\infty \setminus \{1\}$, the factor $[K]_\lambda!$ vanishes for all $K \ge \ord(\lambda)$, and similarly in $\operatorname{char}\kk = p > 0$ the ordinary factorial $K!$ vanishes for all $K \ge p$. Thus the nonvanishing of all positive integer factorials $K! \neq 0$ at $\lambda = 1$ in characteristic~$0$ is the exact algebraic mechanism driving Theorems~\ref{thm:2d} and~\ref{thm:quandle}.
\end{remark}

\subsection{Extension to infinite racks}\label{subsec:infinite}

\begin{corollary}\label{cor:infinite}
Let $\kk$ be a field of characteristic~$0$, and let $X$ be any (possibly infinite) rack containing a finite non-trivial subrack $X_0 \subseteq X$. Then $\BB(X, \mathbf{1})$ contains the finitely generated graded subalgebra $\BB(X_0, \mathbf{1})$ of infinite Gelfand--Kirillov dimension, and hence \mbox{$\GKdim \BB(X, \mathbf{1}) = \infty$}.
\end{corollary}

\begin{proof}
Lemma~\ref{lem:func}(2) holds without finite-dimensionality, giving an injective graded algebra homomorphism $\BB(X_0, \mathbf{1}) \hookrightarrow \BB(X, \mathbf{1})$. By Theorem~\ref{thm:dichotomy}, $\GKdim \BB(X_0, \mathbf{1}) = \infty$. By the definition of $\GKdim$ for infinitely generated algebras (and subalgebra monotonicity~\cite[Lemma~3.1]{KL2000}), it follows that \mbox{$\GKdim \BB(X, \mathbf{1}) = \infty$}. In particular, this applies to any infinite non-quandle rack possessing an element $x \in X$ with $x \trd x \neq x$ whose $\varphi_x$-orbit $O = \{\varphi_x^j(x) : 0 \le j < d\}$ is finite (so $O \cong C_d$ with $d \ge 2$) and to any infinite quandle containing a finite non-trivial subquandle.
\end{proof}

\subsection{Non-freeness of \texorpdfstring{$\BB(\DD_3, \mathbf{1})$}{B(D3, 1)} via explicit degree-4 relations}\label{subsec:nonfree}

Although $\GKdim \BB(\DD_3, \mathbf{1}) = \infty$, the Nichols algebra $\BB(\DD_3, \mathbf{1})$ is genuinely non-free. On $\DD_3 = \{0, 1, 2\}$ ($i \trd j = 2i - j \bmod 3$), every orbit of $c_V$ on $\DD_3^2$ has odd length ($1$ or $3$), so $-1$ is not an eigenvalue of $c_V$ and $\ker(S_2) = \ker(\id + c_V) = 0$; non-trivial relations already occur in degree~$4$, as verified directly by hand below.

\begin{proposition}\label{prop:deg4}
On $\DD_3 = \{0, 1, 2\}$ ($i \trd j = 2i - j \bmod 3$), for any four-letter pattern $\mathrm{pat}(a, b, c)$, define the $\Sn_3$-anti-invariant vector
\[
E_{\mathrm{pat}} := \sum_{(a, b, c) \in \Sn_3} \sgn(a, b, c)\, \mathrm{pat}(a, b, c) \;\in\; T^4(\kk \DD_3),
\]
where $\sgn(a, b, c) \in \{\pm 1\}$ is the sign of the permutation $(0, 1, 2) \mapsto (a, b, c)$. Then
\[
R_1 := E_{abba} - E_{abac} - E_{abcb} \qquad \text{and} \qquad R_2 := -E_{aabb} - 2 E_{abba} + 4 E_{abcb}
\]
are two linearly independent elements of $\ker(S_4)$. In particular, $\BB(\DD_3, \mathbf{1})$ is not a free algebra on $\DD_3$ (i.e., $\BB(\DD_3, \mathbf{1}) \not\cong T(\kk \DD_3)$).
\end{proposition}

\begin{proof}
Set $P := 220 - 110$, $Q := 011 - 022$, and $Z := 201 - 102$ in $T^3(\kk \DD_3)$. Since $\varphi_0$ fixes $0$ and transposes $1 \leftrightarrow 2$, direct evaluation of $\partial_0$ using Lemma~\ref{lem:skew}(1) gives
\[
\partial_0(E_{aabb}) = 2(P - Q), \quad \partial_0(E_{abba}) = P + Q + 2Z, \quad \partial_0(E_{abac}) = Q + Z, \quad \partial_0(E_{abcb}) = P + Z.
\]
Hence $\partial_0(R_1) = (P + Q + 2Z) - (Q + Z) - (P + Z) = 0$ and $\partial_0(R_2) = -2(P - Q) - 2(P + Q + 2Z) + 4(P + Z) = 0$. Because $\Aut(\DD_3) \cong \Sn_3$ acts transitively on $\DD_3$ and each $R_i$ satisfies $\tau(R_i) = \sgn(\tau) R_i$ for $\tau \in \Sn_3$, equivariance $\partial_{\tau(0)} \circ \tau = \tau \circ \partial_0$ implies $\partial_1(R_i) = \partial_2(R_i) = 0$ as well. By Lemma~\ref{lem:skew}(2), $R_1, R_2 \in \ker(S_4)$. Linear independence is immediate because the four patterns have pairwise disjoint supports in $\DD_3^4$, with $R_1 \neq 0$ (coefficient~$1$ on $E_{abba}$) and $E_{aabb}$ occurring in $R_2$ with coefficient~$-1$ and in $R_1$ with coefficient~$0$.
\end{proof}

\subsection{Growth obstructions and open directions}\label{subsec:discussion}

While Theorem~\ref{thm:dichotomy} rules out polynomial growth for every non-trivial finite rack at $\lambda = 1$ in characteristic~$0$, it is illuminating to examine \emph{why} our proofs stop at intermediate super-polynomial growth---$\exp(\Omega(\sqrt{n}))$ in Theorem~\ref{thm:2d} and $\exp((\frac{1}{2\log 2} - o(1))(\log n)^2)$ in Theorem~\ref{thm:quandle} (Figure~\ref{fig:growth}(a))---rather than establishing full exponential growth, and what frontiers remain open.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\begin{axis}[
  name=leftplot,
  width=0.45\textwidth,
  height=5.35cm,
  xlabel={Degree $n$ (log scale)},
  ylabel={$\log_{10}(\text{dimension lower bound})$},
  xmode=log,
  xmin=1, xmax=12000,
  ymin=0, ymax=19.2,
  grid=both,
  grid style={black!10},
  title={\textbf{(a) Proved bounds vs.\ polynomial}},
  title style={font=\bfseries\footnotesize, yshift=3pt},
  legend style={at={(0.5,-0.27)}, anchor=north, legend columns=2, font=\fontsize{5.8}{7}\selectfont, fill=white, draw=black!30, inner sep=2.2pt, column sep=4pt, cells={anchor=west}, row sep=0.6pt},
  tick label style={font=\scriptsize},
  label style={font=\scriptsize},
]
  \addplot[InfRed, line width=1.6pt, mark=*, mark size=1.4pt, mark repeat=2] coordinates {
    (1,0.000) (2,0.000) (3,0.301) (5,0.477) (8,0.778) (12,1.176) (20,1.806)
    (30,2.471) (50,3.563) (80,4.888) (120,6.341) (200,8.688) (300,11.060)
    (400,13.078) (500,14.865) (600,16.487) (700,17.983)
  };
  \addlegendentry{$q(n)$ (Thm.~\ref{thm:2d})}

  \addplot[MechBlue, line width=1.6pt, mark=square*, mark size=1.3pt, mark repeat=2] coordinates {
    (1,0.000) (2,0.000) (3,0.000) (5,0.301) (8,0.602) (12,0.903) (20,1.342)
    (30,1.785) (50,2.431) (80,3.134) (120,3.825) (200,4.813) (300,5.687)
    (450,6.647) (700,7.787) (1000,8.781) (1500,9.993) (2500,11.643)
    (4000,13.284) (6000,14.795) (10000,16.826)
  };
  \addlegendentry{Universal $g_{\min}(n)$ (Thm.~\ref{thm:quandle})}

  \addplot[MechPurple, line width=1.25pt, dashdotted] coordinates {
    (1,0.602) (2,1.000) (3,1.301) (5,1.748) (8,2.217) (12,2.658) (20,3.248)
    (30,3.737) (50,4.370) (80,4.963) (120,5.481) (200,6.138) (300,6.662)
    (450,7.187) (700,7.761) (1000,8.224) (1500,8.752) (2500,9.417)
    (4000,10.029) (6000,10.557) (10000,11.222)
  };
  \addlegendentry{$\tbinom{n+3}{3}$ (trivial $4$-rack)}

  \addplot[FinGreen, line width=1.3pt, dashed] coordinates {
    (1,0.477) (2,0.778) (3,1.000) (5,1.322) (8,1.653) (12,1.959) (20,2.364)
    (30,2.695) (50,3.123) (80,3.521) (120,3.868) (200,4.308) (300,4.658)
    (450,5.008) (700,5.391) (1000,5.700) (1500,6.052) (2500,6.495)
    (4000,6.903) (6000,7.255) (10000,7.699)
  };
  \addlegendentry{$\tbinom{n+2}{2}$ (trivial $3$-rack)}
\end{axis}

\begin{axis}[
  at={(leftplot.east)},
  anchor=west,
  xshift=1.55cm,
  width=0.38\textwidth,
  height=5.35cm,
  xlabel={Degree $n$ (linear scale)},
  ylabel={$\log_{10} \dim_\kk \BB^n(X, \mathbf{1})$},
  xmin=0.7, xmax=7.3,
  ymin=0.0, ymax=3.75,
  xtick={1,2,3,4,5,6,7},
  ytick={0,1,2,3},
  grid=both,
  grid style={black!10},
  title={\textbf{(b) Exact small-degree growth}},
  title style={font=\bfseries\footnotesize, yshift=3pt},
  legend style={at={(0.5,-0.27)}, anchor=north, legend columns=2, font=\fontsize{5.8}{7}\selectfont, fill=white, draw=black!30, inner sep=2.2pt, column sep=4pt, cells={anchor=west}, row sep=0.6pt},
  tick label style={font=\scriptsize},
  label style={font=\scriptsize},
]
  \addplot[MechPurple, mark=square*, mark size=1.8pt, line width=1.3pt] coordinates {
    (1,0.602) (2,1.204) (3,1.792) (4,2.380) (5,2.960)
  };
  \addlegendentry{$\TT_4$ ($n \le 5$)}

  \addplot[InfRed, mark=*, mark size=1.9pt, line width=1.5pt] coordinates {
    (1,0.477) (2,0.954) (3,1.431) (4,1.898) (5,2.352) (6,2.807) (7,3.259)
  };
  \addlegendentry{$\DD_3$ ($n \le 7$)}

  \addplot[MechBlue, mark=triangle*, mark size=2.1pt, line width=1.3pt] coordinates {
    (1,0.301) (2,0.477) (3,0.699) (4,0.903) (5,1.114) (6,1.322) (7,1.531)
  };
  \addlegendentry{$C_2$ ($n \le 7$)}

  \addplot[FinGreen, dashed, mark=o, mark size=1.8pt, line width=1.2pt] coordinates {
    (1,0.477) (2,0.778) (3,1.000) (4,1.176) (5,1.322) (6,1.447) (7,1.556)
  };
  \addlegendentry{$\tbinom{n+2}{2}$ (trivial $3$-rack)}
\end{axis}
\end{tikzpicture}
\caption{Quantitative growth hierarchy at $\lambda = 1$. \textbf{(a)}~On a log--log plot, any polynomial Hilbert series ($\GKdim < \infty$) is asymptotically a straight line (illustrated by $\binom{n+2}{2}$ for a trivial $3$-rack and $\binom{n+3}{3}$ for a trivial $4$-rack). Both the distinct-part partition bound $q(n)$ (Theorem~\ref{thm:2d}) and the universal minimal recursion bound $g_{\min}(n)$ of Theorem~\ref{thm:quandle} (defined by $g_{\min}(0) = g_{\min}(1) = 1$ and $g_{\min}(n) = \sum_{m=0}^{\lfloor (n-2)/2 \rfloor} g_{\min}(m)$ for $n \ge 2$) curve strictly upward, overtaking every straight line ($g_{\min}(n)$ overtakes $\binom{n+2}{2}$ at $n = 126$ and $\binom{n+3}{3}$ at $n = 688$). \textbf{(b)}~Direct small-degree exact Hilbert series for $\TT_4$, $\DD_3$, and $C_2$ lie cleanly on straight lines on a semi-log scale, motivating Conjecture~\ref{conj:exp}.}
\label{fig:growth}
\end{figure}

\paragraph{Obstructions to naive exponential upgrades.}
In Theorem~\ref{thm:2d}, one might hope that the $2$-generator subalgebra $\langle v_0, y_1 \rangle \subset \BB(W, c_W)$ (where $y_1 = v_0 v_1 - \zeta v_1 v_0$ has degree~$2$) is always free, which would yield immediate Fibonacci growth $\ge F_{n+1} = \Theta(\phi^n)$ (with $F_1 = F_2 = 1$ and $\phi = (1+\sqrt{5})/2$). Indeed, for the $2$-element cyclic rack $C_2$ ($\zeta = \mu = -1$), the quadratic relation $v_1^2 = 0$ holds and $\dim_\kk \BB^n(C_2, \mathbf{1})$ agrees with the Fibonacci numbers $F_{n+2}$ for $0 \le n \le 12$ (before higher relations enter in degree~$13$). However, for general $(\zeta, \mu)$ in Theorem~\ref{thm:2d}, root-of-unity resonances create genuine relations inside $\langle v_0, y_1 \rangle$: for instance, at $\mu = -1$ and a primitive $6$-th root of unity $\zeta$ (so $\zeta^2 - \zeta + 1 = 0$), direct skew-derivation computation shows that the nonzero tensor $f := v_0 y_1^2 - y_1 v_0 y_1 + y_1^2 v_0 \in T^{3,2}(W)$ (bidegree $(3, 2)$ in $v_0, v_1$, having coefficient~$1$ on $v_0^2 v_1 v_0 v_1$) satisfies $\partial_0(f) = (\zeta^2 - \zeta + 1)y_1^2 = 0$ and $\partial_1(f) = (1 - \zeta)(1 + \mu)\, v_0 y_1 v_0 = 0$, while $\partial_0\partial_1(y_1^2) = (1 - \zeta)(1 + \mu\zeta)\, y_1 = (1 - \zeta)^2 y_1 \neq 0$ ensures $y_1^2 \neq 0$ in $\BB^4(W, c_W)$; thus $f \in \ker(S_5)$ yields a non-trivial degree-$5$ braided-Serre relation inside $\langle v_0, y_1 \rangle \subset \BB(W, c_W)$. Restricting to strictly increasing indices $k_1 < \cdots < k_r$ in Theorem~\ref{thm:2d} completely sidesteps every such resonance at the cost of replacing exponential growth by $q(n)$.

Similarly, in Theorem~\ref{thm:quandle}, the operator $\Phi_k = \frac{1}{k!}\partial_c^k \circ \partial_a$ requires $k \ge m + 1$ copies of $b$ to decode an arbitrary length-$m$ word, forcing the halving compression $n \mapsto \lfloor (n-2)/2 \rfloor$ that produces $\exp(\Theta(\log^2 n))$ rather than $\exp(\Theta(n))$. Yet direct small-degree rank computations of the quantum symmetrizers $S_n$ (unused in any proof above) consistently exhibit steep exponential growth across every non-trivial finite rack tested: writing $\TT_4 = \Aff(\mathbb{F}_4, \omega) = (\mathbb{F}_4, i \trd j = (1 - \omega)i + \omega j)$ ($\omega \in \mathbb{F}_4 \setminus \mathbb{F}_2$) for the $4$-element tetrahedral quandle, $\Aff(\ZZ/5\ZZ, 2) = (\ZZ/5\ZZ, i \trd j = 2j - i)$ for a $5$-element affine quandle, and $\DD_5 = (\ZZ/5\ZZ, i \trd j = 2i - j)$ for the $5$-element dihedral quandle, $\dim_\kk \BB^n(X, \mathbf{1})$ begins $3, 9, 27, 79, 225, 641, 1815$ for $\DD_3$; $4, 16, 62, 240, 912$ for $\TT_4$; $5, 20, 75, 275, 1000$ for $\Aff(\ZZ/5\ZZ, 2)$; and $5, 25, 115, 523, 2345$ for $\DD_5$ (Figure~\ref{fig:growth}(b) plots $\TT_4$, $\DD_3$, and $C_2$). Motivated by this stark contrast between the subexponential lower bounds produced by our skew-derivation projections and the rapid empirical growth ratios observed in every example, we expect that the true growth is always exponential:

\goodbreak
\begin{conjecture}[Exponential growth]\label{conj:exp}
Over any field $\kk$ of characteristic~$0$, for every finite non-trivial rack $X$, the Nichols algebra $\BB(X, \mathbf{1})$ has strictly exponential growth:
\[
\liminf_{n \to \infty} \bigl(\dim_\kk \BB^n(X, \mathbf{1})\bigr)^{1/n} \;>\; 1.
\]
\end{conjecture}

Finally, looking back at Figure~\ref{fig:before-after}(a), the constant-cocycle landscape over $\kk$ of characteristic~$0$ now leaves open precisely the non-trivial roots of unity $\lambda \in \GG_\infty \setminus \{1\}$: at $\lambda = -1$ both finite- and infinite-dimensional examples occur~\cite{FK1999,MS2000,AG2003,AAHLRV2026}, whereas for primitive roots of unity of order $N \ge 3$ no general $\GKdim$ criterion is yet known. Understanding whether a sharp dichotomy or a richer family of finite-$\GKdim$ algebras emerges at higher roots of unity remains an inviting next frontier.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.

\end{document}